\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{15,68,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Closed cubes in the real hierarchy and the complexity of geometric matching},
pdfauthor={David Ganz},pdfsubject={Real complexity and semialgebraic geometry}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}

\newcommand{\bc}{\mathrm{bc}\text{-}}
\newcommand{\ev}{\mathsf E}
\newcommand{\dist}{\operatorname{dist}}
\title{\bfseries Closed cubes in the real hierarchy\\and the complexity of geometric matching}
\author{David Ganz}
\date{}
\pdftrailerid{}
\usepackage{microtype,fancyhdr}
\allowdisplaybreaks[2]
\begin{document}
\maketitle
\vspace{-1.8em}
\begin{abstract}
We prove that each fixed level of the real hierarchy has a complete
truth problem over closed cubes with a single strict polynomial inequality
of degree at most four. For prefixes ending existentially, a system of
quadratic equations also suffices. This proves Conjecture~1.5 of Schaefer
and \v{S}tefankovi\v{c}. The main step replaces a universal--existential
pair over open cubes by a covering test on closed cubes. In universal
dimension $d$ the test needs at most $d+1$ scales, and this is sharp
even for a sum of squares of quadratics. We also obtain a normal form
with one sphere per block. The quartic test can have a planar
interaction graph of maximum degree three and bounded integer
coefficients. We compare exact decision with the promise of an
explicit gap. For partial correlation matrices on a forest we determine
the rank needed for a Lipschitz completion map. We prove
$\exists\forall\exists\R$-completeness of Hausdorff matching under
translations and under ambient Euclidean isometries, with hardness on
compact nonsingular quartic hypersurfaces and, separately, on compact
star-shaped semialgebraic sets. We give a mixed real--Boolean characterization
of semialgebraic shattering and prove $\exists\forall\R$-completeness
of the existence of an isolated point on a compact quartic zero set.
\end{abstract}

\tableofcontents

\section{Introduction}

An existential witness for every point of an open cube can approach
the boundary arbitrarily closely, even near an interior point of the
universal domain. Consider the true sentence
\[
 \forall y\in(-1,1)\ \exists z\in(-1,1)
 \qquad y(z-1+y^2)=0 .
\]
For $y\ne0$ the only witness is $1-y^2$. At zero we can choose $z=0$.
Consequently, replacing the witness interval by any fixed smaller closed
interval fails on a punctured neighborhood of zero. Shrinking the universal
interval at its endpoints does nothing to remove this obstruction.

We replace the requirement of a uniform margin by several simultaneous
tests. At scale $s$, one may move the universal input by at most $s^K$
and must then find an \emph{exact} witness at distance at least $s$
from the boundary, with an exception for reaching a face of the universal
cube. The universal input determines which of finitely
many scales succeeds. A dimension argument bounds their number. A
separate degree estimate makes the allowed motion small enough to
detect a single missing input. The distinction between these two
arguments matters because the covering theorem itself holds for
arbitrarily large $K$.

\subsection{Model and results}
All reductions are deterministic polynomial-time many-one reductions
on finite strings. A fixed alternating prefix of $k$ nonempty blocks
of real variables defines a truth problem with a quantifier-free Boolean
combination of polynomial sign tests as matrix. Block sizes are part of
the input. Polynomials have binary integer coefficients, or rational
coefficients with denominators cleared by positive factors. A polynomial
written as a list of monomials with binary exponents admits polynomial-size
arithmetic gates. The unrestricted classes $\Sigma_k\R$ and $\Pi_k\R$
are the closures under these reductions of the truth problems starting
existentially and universally, respectively. A displayed sequence of
quantifiers followed by $\R$ denotes the corresponding class.

Write $I=[-1,1]$ and $J=(-1,1)$. Following \cite{SS}, the prefix
$\bc$ restricts each block to a power of $I$. A superscript $<$ allows
only strict comparisons and the positive connectives $\land,\lor$,
and $\le$ has the analogous weak meaning. Distinct coordinates of a
block vary independently. All degree bounds below refer to total degree.
For a prefix $\mathcal P$ we use $\mathcal P\R$ for its unrestricted
class.

\begin{theorem}[Closed normal forms]\label{thm:main}
Fix an alternating prefix $\mathcal P$ of length $k\ge1$.
\begin{enumerate}
\item If the final block is existential, truth on closed cubes with a
matrix consisting of simultaneous integer quadratic equations is
$\mathcal P\R$-complete. Equivalently one may use a single equation
$F=0$ with $F$ a sum of squares of polynomials of degree at most two.
\item For either final quantifier, truth on closed cubes with a single
test $G<0$ is $\mathcal P\R$-complete for integer polynomials of
degree at most four. The same holds with $G\le0$.
\end{enumerate}
In particular, for every fixed $k$,
\[
 \Sigma_k\R=\bc\Sigma_k^{<}\R=\bc\Sigma_k^{\le}\R,
 \qquad
 \Pi_k\R=\bc\Pi_k^{<}\R=\bc\Pi_k^{\le}\R .
\]
\end{theorem}

The first equality answers Conjecture~1.5 of the corrected version
of \cite{SS}. Its Propositions~2.12--2.14 distinguish three questions:
bounded open quantification, bounded closed quantification with
arbitrary signs, and the relation among restricted signatures on closed
domains. The difficulty here is passing from the first to the third.
Mixed signs permit simple domain guards, but a guard can introduce
the missing comparison. The low-level precedents include the quartic
positivity reduction of Ouaknine and Worrell \cite[Theorem~5.1]{OW},
work on compact escape by D'Costa et al.\ \cite{Escape}, and the
Hausdorff distance theorem of Jungeblut, Kleist and Miltzow \cite{JKM}.
See \cite[Proposition~2.18]{SS} for level two.

The reduction also works with a single Euclidean sphere for each
quantifier block in the equation problem (Theorem~\ref{thm:sphere}).
For the geometric consequences, the third-level case allows the
variables of a logical instance to be realized by bounded coordinates
and all exact tests to be imposed by equations. Theorem~\ref{thm:matching}
uses this to treat Hausdorff matching under translations and rigid
motions. The metric there is extrinsic. In the terminology of the
compendium \cite{SCM}, this concerns A43 and A-Open6.
Theorem~\ref{thm:shattering} identifies the mixed prefix of A-Open5,
where the universal block ranges over label patterns. It leaves open
the comparison of that class with a fully real prefix.
Theorem~\ref{thm:isolated} treats A-Open3. The latter reduction requires
only the second-level case, so its use of closed cubes can also be
justified by the earlier results.

\subsection{How the results fit together}
The proof of Theorem~\ref{thm:main} ends in
Section~\ref{sec:prefix}. There are two ways to sharpen the
reduction. Section~\ref{qq:depth} measures how many scales an
individual exhaustion needs. Sections~\ref{qq:planar}--\ref{qq:gap}
control the graph and coefficients of the final polynomial
and compare an exact sign with an explicit numerical gap.
The two comparisons can have very different precision requirements,
even on planar graphs of maximum degree three.

Sections~\ref{qq:domains} and~\ref{sec:corr} examine the spaces
over which a move can be made. A forest of $m$ correlations
already gives the cube at rank two, but a Lipschitz choice of
completions needs rank $m+1$. The geometry of witnesses thus
depends on more than the set of attainable values.

The geometric applications begin with three reductions in
Sections~\ref{sec:geo-matching}--\ref{sec:basiclocal}. The
matching construction is extended in Sections~\ref{gg:motions}--\ref{gg:star}.
The last two applications, Sections~\ref{gg:vc} and~\ref{gg:local},
ask how much of the logical information survives when the
members of a family must be subspaces or when isolated points
are replaced by points of small local dimension.

\section{Two uses of quantitative elimination}

For a predicate $B(s)$, with any other parameters held fixed, write
\[
 \ev_s B(s)\quad\Longleftrightarrow\quad
 \exists \epsilon>0\ \forall s\ (0<s<\epsilon\ \Longrightarrow\ B(s)).
\]
In $\ev_{s_1}\cdots\ev_{s_m}B$ the cutoff for $s_i$ may depend on
$s_1,\ldots,s_{i-1}$. This notation describes the analysis.
The output formulas will contain no such additional blocks.

\begin{lemma}[Degree and height bounds]\label{lem:bounds}
For a fixed bound on the number of quantifier blocks, consider a formula
of length $N$ with integer or rational data, explicitly given variables
and atomic polynomials of bounded degree. There is an equivalent
quantifier-free formula whose integer polynomials have both degree
and coefficient bit size at most $2^{p(N)}$ for a fixed polynomial $p$.
The same conclusion holds for degrees at most $2^{\mathrm{poly}(N)}$
in explicit sparse representation. Free coordinates are included
in the size bound.
\end{lemma}
\begin{proof}
Apply the block elimination bound of Basu, Pollack and Roy
\cite{BPR96,BPR} in the form of \cite[Theorem~2.27]{Basu}.
With block sizes $n_1,\dots,n_\omega$, free dimension $\ell$,
degree bound $b\ge2$ and coefficient bit bound $\tau$, one can
majorize both bounds by
\[
 (\tau+1)b^{C_\omega(\ell+1)\prod_{j=1}^\omega(n_j+1)}
\]
after increasing a constant for fixed $\omega$. Clearing denominators
costs polynomial bit size. Interval restrictions add linear tests.
Taking logarithms gives the claim.
\end{proof}

We fix polynomial majorants from this bound once for each fixed block
limit. Rounding up and increasing the constant term for small instances
is harmless. The reduction computes their values on formula lengths.
It never constructs the eliminated polynomials. For the distinction
between nested small parameters and substitution of an actual rational
number, compare the ordered infinitesimals in \cite{Basu}.

\begin{lemma}[One parameter for many scales]\label{lem:curve}
Let $B(x,s_1,\ldots,s_m)$ admit a quantifier-free representation
of degree strictly below $D$ with $D\ge2$ an integer. For each fixed $x$,
\[
 \ev_{s_1}\cdots\ev_{s_m}B(x,s_1,\ldots,s_m)
 \ \Longleftrightarrow\
 \ev_t B(x,t,t^D,\ldots,t^{D^{m-1}}).
\]
The assertion also holds with $B$ replaced by its negation.
\end{lemma}
\begin{proof}
Specialize $x$. For a nonzero polynomial in the representation,
order its exponent vectors lexicographically from the last coordinate
to the first. The first coefficient in this order gives its sign
under the iterated eventual quantifiers. Indeed, regard the polynomial
as a polynomial in $s_m$. Its first nonzero coefficient polynomial
has fixed nonzero sign under the earlier eventual quantifiers by
induction. For those choices of the earlier variables the univariate
leading term at zero determines the sign. Identically zero polynomials
give sign zero. After substitution the exponent of a monomial with
vector $\alpha$ is $\sum_i \alpha_i D^{i-1}$. The degree condition
makes all digits smaller than $D$, so this preserves the order without
collisions. There are finitely many signs, and their eventual conditions
can be intersected at each step. Thus the same Boolean value results
on both sides.
\end{proof}

\begin{lemma}[Sampling at zero]\label{lem:sample}
Suppose a formula $B(t)$ as in Lemma~\ref{lem:bounds} has no free
variable other than $t$. In polynomial time one can choose a
polynomially bounded integer $h\ge1$ such that $B$ is constant on
$(0,\delta]$, where $\delta=2^{-2^h}$. In particular,
$\ev_t B(t)$ is equivalent to $B(\delta)$.
\end{lemma}
\begin{proof}
Let $L=2^{p(N)}$ bound the eliminated coefficient bit size. Factor
out all powers of $t$ from each nonzero polynomial. The remaining
constant term has absolute value at least one. For $0<t<1$ the
remaining tail has absolute value at most $2^L t/(1-t)$.
Choose $h$ with $2^h>L+2$, for instance $p(N)+3$ with an integer
majorant. Then the tail has absolute value less than one on the
claimed interval. Its sign cannot change the sign of the constant term.
\end{proof}

The rational number $\delta$ itself can have exponentially many bits.
Its specification on a cube uses $h+1$ coordinates
\[
 2b_0=1,\qquad b_{i+1}=b_i^2\quad(0\le i<h).
\]
The first lemma on scales permits free parameters but gives no
common small $t$ for all their specializations. For instance $t<x$
holds eventually for every positive $x$ with no common cutoff as $x$
decreases to zero. We use Lemma~\ref{lem:sample} only after eliminating
such dependencies.

\section{A finite covering theorem}\label{sec:cover}
Let $Y$ be a nonempty compact semialgebraic set of dimension $d$ in
Euclidean space. Use the sup norm and write $N_a(C)$ for the closed
$a$-neighborhood of $C$ relative to $Y$. Let $(C_s)_{0<s\le1}$ be
a semialgebraic family of nonempty compact subsets of $Y$ satisfying
\[
 C_s\subseteq C_r\quad(0<r\le s\le1).
\]
The hypothesis that the family is semialgebraic includes the scale as
a variable in its description.

\begin{theorem}[Finitely many scales]\label{thm:cover}
If $\bigcup_{s>0}C_s=Y$, then for \emph{every} function
$\rho:(0,1]\to(0,\infty)$, with $m=d+1$,
\[
 \ev_{s_1}\cdots\ev_{s_m}
 \left[ Y=\bigcup_{i=1}^m N_{\rho(s_i)}(C_{s_i})\right].
\]
\end{theorem}
\begin{proof}
For compact semialgebraic $A\subseteq Y$ define
\[
 L(A)=\bigcap_{0<r\le1}\overline{A\setminus C_r}.
\]
This compact subset of $A$ is semialgebraic. Indeed, membership at
$p$ requires that for every $r$ and every positive radius there be a
point of $A\setminus C_r$ inside the ball about $p$. This is a
first-order condition.

If $A$ is nonempty then $L(A)$ has empty interior relative to $A$.
Otherwise take a nonempty relatively open $U\subseteq A$ contained in
$L(A)$. The relatively closed sets $U\cap C_{1/j}$, $j\ge1$, cover $U$
by nesting and coverage. The locally compact metric space $U$ is Baire.
One of these closed sets contains a nonempty relatively open part of
$U$, hence of $A$. Every point of that part misses
$\overline{A\setminus C_{1/j}}$, a contradiction. Thus
$A\setminus L(A)$ is dense in $A$, and the dimension bound for the
frontier of a definable set \cite[Theorem~3.22]{Coste} yields
\[
 \dim L(A)<\dim(A\setminus L(A))\le\dim A,
\]
with the convention that $\dim\varnothing=-\infty$.

Put $A_0=Y$ and $A_{j+1}=L(A_j)$. Then $A_m=\varnothing$.
If the conclusion fails, there are arbitrarily small $s_1$, and for
each such choice arbitrarily small $s_2$, and so on, with points
missed by all $m$ neighborhoods. These points of $A_0$ have distance
at least $\rho(s_i)>0$ from each $C_{s_i}$.

Suppose at stage $j$ that witnesses in $A_j$ with these weak lower
bounds exist for the remaining nested choices of $m-j$ scales.
Fix all but the last of these scales. Choose a sequence of last
scales tending to zero and take a convergent subsequence of witnesses
in $A_j$. For any fixed $r>0$ in the index interval, the sequence
eventually avoids $C_r$ by nesting and positivity of the last bound.
Its limit belongs to $L(A_j)$. All earlier distance lower bounds
persist by continuity, since their scales were fixed. This gives
the inductive assertion with one fewer scale. At $j=m$ it gives a
point of $A_m$, a contradiction.
\end{proof}

This proof only uses definability to control the dimension of the sets
$A_j$. Thus the same statement holds for compact definable families
in any o-minimal expansion of the real field, using the same dimension
theorem. The subsequent degree bounds concern semialgebraic input.
The proof also gives the sharper count $\min\{j:A_j=\varnothing\}$
when the dimension drops by more than one at some stage.

\section{Closing a universal--existential pair}
Consider
\begin{equation}\label{eq:pair}
 \forall y\in J^d\ \exists z\in J^e\quad R(x,y,z),
\end{equation}
where $x$ collects the earlier real parameters. Assume $d,e\ge1$,
padding by unused variables if necessary. On the closed cubes $R$
is given by a positive combination of equations and weak inequalities,
possibly preceded by a suffix of closed cube quantifiers. Its truth set
is closed. To see this, start with the closed atoms and use finite unions
and intersections. An existential step projects along a compact factor,
and a universal step intersects closed slices. The same reasoning works
with free parameters in a closed interval, including its endpoints.

Write $Y=I^d$ and $\mu(z)=1-\max_j |z_j|$. For fixed $x$ use
\[
 C_s(x)=\partial Y\ \cup\
 \{v\in Y:\exists z\in I^e,\ \mu(z)\ge s,\ R(x,v,z)\},
 \qquad 0<s\le1.
\]
These are compact nested semialgebraic sets. They cover $Y$ exactly
when \eqref{eq:pair} holds at $x$. Adding the boundary makes the
truth values of $R$ on the faces irrelevant.

\begin{proposition}\label{prop:pair}
There are powers of two $K,D\ge2$ with polynomially bounded, efficiently
computable logarithms such that, writing $m=d+1$ and $s_i=t^{D^{i-1}}$,
\eqref{eq:pair} is equivalent at every fixed $x$ to
\[
 \ev_t H(x,t),\qquad
 H(x,t):\quad Y=\bigcup_{i=1}^m N_{s_i^K}(C_{s_i}(x)).
\]
For $0<t\le1$ the predicate $H$ has a polynomial-size closed-cube
description with a positive weak matrix and the same block pattern
as \eqref{eq:pair}, including its suffix. The description extends
to a closed relation at $t=0$.
\end{proposition}
\begin{proof}
Keep the radius independent of the margin in the first degree estimate.
Define
\[
 P(x,y,s,r):\quad
 \exists v\in C_s(x)\quad \|v-y\|_\infty\le r .
\]
By Lemma~\ref{lem:bounds} choose $K$ strictly larger than the eliminated
degree for $P$ with all displayed arguments free. If the pair fails,
some $y_*\in J^d$ lies in none of the $C_s(x)$. For each fixed
$s>0$ its distance from $C_s(x)$ is positive by compactness.
In particular $\ev_s\ev_r\neg P(x,y_*,s,r)$. By
Lemma~\ref{lem:curve} with base $K$,
\[
 \ev_s\neg P(x,y_*,s,s^K).
\]
The same missed input works for all sufficiently small $s$.

Next form the predicate with $m$ independent scales
\begin{equation}\label{eq:G}
 G(x,s_1,\ldots,s_m):\quad
 \forall y\in Y\quad \bigvee_{i=1}^m P(x,y,s_i,s_i^K).
\end{equation}
An explicit implementation uses just one copy of $R$. Choose $v,z$
in the existential block after $y$ and form $r_i=s_i^K$ by squaring
in that block. Put $B_i=[\|v-y\|_\infty\le r_i]$,
$M_i=[\mu(z)\ge s_i]$ and $T=[v\in\partial Y]$. Require all gate
equations and the condition
\[
 \left(T\land\bigvee_{i=1}^m B_i\right)
 \ \lor\
 \left(R(x,v,z)\land\bigvee_{i=1}^m(B_i\land M_i)\right).
\]
The existential witnesses may depend on $y$ and need satisfy only
one alternative. In the second alternative the \emph{same} index
governs distance and margin. The face test is a disjunction of
coordinate equalities, while distance and margin use linear inequalities.
Bound variables in the suffix of $R$ occur in no other operand,
so the suffix can be pulled outside the connectives without duplication.
Every quantified domain is nonempty.

Apply Lemma~\ref{lem:bounds} now to \eqref{eq:G}, including its gates.
Choose $D$ strictly larger than this second eliminated degree.
If the pair is true, Theorem~\ref{thm:cover} with $\rho(s)=s^K$
gives $\ev_{s_1}\cdots\ev_{s_m}G$. Lemma~\ref{lem:curve} turns this
into $\ev_t H$. If the pair is false, $y_*$ defeats all $m$ scales
for every sufficiently small positive $t$ because each scale tends
to zero. The powers $s_{i+1}=s_i^D$ are another chain in the same
existential block. All outputs lie in $I$, and at $t=0$ the identical
weak tests and gates define a closed relation, without imposing a
prescribed truth value there.

For clarity, if $p$ is a majorant from Lemma~\ref{lem:bounds} and
$N_P,N_G$ are the lengths of the two descriptions, we may take
$\log_2 K=p(N_P)+1$ and $\log_2 D=p(N_G)+1$. The first logarithm
enters the size of $G$ polynomially. The second is chosen only after
$G$ has been written. The new chains in $H$ have total length
$O(m(\log K+\log D))$. There is no need to compute the iterated
sets $L(A)$ or bound their description lengths.
\end{proof}

\subsection{Sharpness even for a single quartic}
\begin{proposition}\label{prop:sharp}
For every $d\ge1$ there is a true open pair of universal dimension
$d$ defined by a sum of squares of quadratics for which every list
of at most $d$ scales in $(0,1/2)$ fails the test of
Proposition~\ref{prop:pair}, for any integer $K\ge2$.
\end{proposition}
\begin{proof}
Take existential coordinates $w,z\in J^d$ and the equation
\[
 \sum_{j=1}^d\left((2w_j-y_j^2)^2+
               y_j^2(z_j-1+w_j)^2\right)=0.
\]
Use $w_j=y_j^2/2$ and $z_j=1-w_j$ when $y_j\ne0$, with $z_j=0$
otherwise. For $s<1/2$ all $w_j$ satisfy the margin, and the
coordinates $v_j$ admitted by the witness condition are precisely
those with $v_j=0$ or $|v_j|\ge\sqrt{2s}$.

Given $d$ scales, set $y_i=s_i/2$ for $1\le i\le d$. The point
is at distance greater than $1/2$ from the boundary. At the $i$th
scale, changing coordinate $i$ to an admitted value costs at least
$s_i/2>s_i^K$. Shorter lists may be padded by repetition.
Conversely, choose $d+1$ scales with
$2s_{i+1}\le s_i^{2K}$. The intervals $(s_i^K,\sqrt{2s_i})$
are disjoint. At least one contains no absolute coordinate of a
given $y$. At that scale replace the coordinates of magnitude at most
$s_i^K$ by zero and keep the others. This gives the desired nearby
point directly.
\end{proof}
The lower bound concerns unions of neighborhoods with the prescribed
radii. It gives no lower bound on arbitrary reductions.

\section{Preserving the quantifier blocks}\label{sec:prefix}

\subsection{A starting problem on open cubes}
For prefixes ending existentially we use the open-cube equation problem
of \cite[Proposition~2.12]{SS}. We include a construction to specify
how the arithmetic and bit costs are handled.

First move all arithmetic gates over $\R$ to the final existential
block, imposing their quadratic defining equations. For every tested
gate value $f$ introduce three bits $b_-,b_0,b_+$ summing to one.
Bits are enforced by $b^2=b$. Impose $b_0 f=0$ and
\[
 b_+(fu^2-1)=0,\qquad b_-((-f)v^2-1)=0
\]
with fresh unrestricted real variables and intermediate product gates
to keep degree at most two. A nonzero value fixes the correct sign
because only one choice admits these equations. The zero case forces
$b_0=1$. Evaluate the Boolean formula by bit gates, using products
for conjunction and $1-b$ for negation, and require output one.
This gives a conjunction of quadratic equations. Every step is
pointwise equivalent after the new existential choices.

For every unrestricted coordinate, including every witness just
introduced, substitute the bijection
\[
 u=\frac{a}{1-a^2}=\frac{p}{q},\qquad
 a\in J,\quad p=a/2,\quad q=(1-a^2)/2.
\]
Its derivative is positive and the two endpoint limits are infinite
with opposite signs. Compute $p,q$ for all coordinates in the final
open block. For each quadratic equation in variables indexed by $S$,
clear the denominator $\prod_{i\in S}q_i^2$. Each resulting monomial
before multiplication by its coefficient is
$\prod_{i\in S}p_i^{\alpha_i}q_i^{2-\alpha_i}$.
The factors have magnitude at most $1/2$. Compute the product by fresh
gates in $J$ and leave the integer coefficients in a linear equation.
Constant equations can be retained directly. The denominators are
strictly positive on $J$. Thus no additional solutions arise, and no
unbounded intermediate result needs storage inside the cube. The sum
of the squared residuals is a quartic of polynomial description length.
This also shows directly how to start from unrestricted formulas
with arbitrary Boolean signs.

\subsection{Eliminating the open blocks}
Process open universal--existential pairs from the inside out.
After each step the suffix already processed is a closed-cube formula
with a positive weak matrix defining a closed relation on the closed
domains of \emph{all} its earlier parameters. The initial equation
has this property. At each pair use Proposition~\ref{prop:pair}.

\paragraph{A preceding existential block is available.}
Adjoin to that open block a variable $a\in J$ and write $c=(1+a)/2$.
Adjoin a coordinate $u\in[0,1]$ to the universal block $y$, which
now ranges over $Y$. If $H(x,t)$ starts with $\forall y\in Y$
and has remaining formula $H_0(x,t,y)$, require
\begin{equation}\label{eq:insert}
 \forall (u,y)\in[0,1]\times Y\quad
 \bigl[cu=0\ \lor\ H_0(x,cu,y)\bigr].
\end{equation}
For fixed outer choices $x$, there is a $c\in(0,1)$ satisfying
\eqref{eq:insert} exactly when $\ev_t H(x,t)$. Indeed the positive
arguments tested fill $(0,c]$, and one can choose $c$ strictly below
any eventual cutoff. The coordinate $a$ belongs to the same block as
the preceding existential choices, so its dependence on earlier
variables is legitimate. The zero alternative also makes the test
closed at $a=-1$ when that earlier block is processed. One can compute
$t=cu$ with a separate gate in the existential block after $(u,y)$.
Its value is uniquely forced even when the zero alternative is used.
All quantifiers can be moved outside that alternative.

\paragraph{The outermost pair starts universally.}
Here there is no free parameter $x$. Apply Lemma~\ref{lem:sample} to
$H(t)$, including all auxiliary gates. Test $H(\delta)$ by adding
the constant chain in the existential block immediately after $y$.
Although these gates follow $y$, their values are unique and independent
of it. This handles the outermost pair without a new leading block.

\paragraph{One initial open existential block remains.}
In this case the remaining statement is $\exists x\in J^b\,R(x)$.
For $t>0$ test
\[
 B(t):\quad \exists x\in I^b\quad \mu(x)\ge t\ \land\ R(x).
\]
An interior witness works for all sufficiently small $t>0$. A witness
at any positive $t$ lies in the interior. Consequently the required
test is $B(\delta)$ by Lemma~\ref{lem:sample}, with constant gates
in the initial block. This includes the one-block case.

We replace intervals $[0,1]$ by affine images of $I$.
Each step uses a polynomial in the current length for a fixed number
of blocks, and there are at most $k$ steps. All powers are stored by
chains of squarings, so atomic degrees remain bounded. In particular,
gate equations are retained as equations throughout, without substituting
their expanded expressions into later tests.

\subsection{The final equations}
For completeness we describe the bounded compilation of the resulting
positive weak matrix, cf.\ \cite[Lemma~2.15]{SS}. Compute each monomial
by products in $I$, and for each polynomial $f$ divide its linear
combination of these values by $M=\max(1,\sum |c_\alpha|)$, where
$c_\alpha$ are its coefficients. The resulting output $v=f/M$ lies
in $I$. For each atomic test introduce a bit $b$ meaning that the
proof of the Boolean formula uses this atom. Impose $bv=0$ for an
equation. For $v\ge0$ impose
\[
 w=u^2,\qquad b(v-w)=0,\qquad u,w\in I.
\]
A true atom permits $b=1$, and a false one forces $b=0$. Evaluate
the positive Boolean formula on these bits by products for conjunction
and $b+b'-bb'$ for disjunction. A final value of one is possible
exactly when the original matrix is true, by monotonicity. Every
new variable belongs to the last existential block. Clearing denominators
gives quadratic integer equations. Summing their squares produces a
single nonnegative integer quartic $F$ of polynomial size. The reverse
reduction to unrestricted truth uses coordinate guards on the domains.
This proves part~1 of Theorem~\ref{thm:main}.

\subsection{A single strict test}
Let the final block still be existential. For the equation $F=0$
let $B(t)$ be the same closed-cube sentence with $F\le t$ in the
matrix. As a subset of $I$ its truth set is closed by the compact
projection and intersection argument. It is also upward closed.
Lemma~\ref{lem:sample} therefore gives
\[
 B(0)\quad\Longleftrightarrow\quad B(\delta),\qquad
 \delta=2^{-2^h},\quad h\ge1 .
\]
Add variables $b_0,\ldots,b_h\in I$ to the final block. With
$A=2^{h+2}$ use the single strict inequality
\begin{equation}\label{eq:strict}
 F+A^2\left((b_0-1/2)^2+
    \sum_{i=0}^{h-1}(b_{i+1}-b_i^2)^2\right)<b_h^2 .
\end{equation}
Exact solutions of $F=0$ admit the exact chain
$d_i=2^{-2^i}$, which gives strict slack. Conversely, since $F$
is nonnegative, \eqref{eq:strict} implies $b_h\ne0$ and every
residual has absolute value below $\eta=|b_h|/A$. On $I$ squaring
has Lipschitz constant two. Hence
\[
 |b_i-d_i|\le(2^{i+1}-1)\eta,\qquad
 |b_h-\delta|<|b_h|/2 .
\]
It follows that $F<b_h^2<4\delta^2\le\delta$. The strict sentence is
therefore implied by $B(0)$ and implies $B(\delta)$, also in the
presence of the preceding alternating blocks. Multiplication by four
clears the denominator, and $A^2$ has polynomial bit length.
The weak test $F\le0$ already expresses equality.

For a prefix ending universally, negate the original sentence and
apply the construction to its dual prefix. Negating the resulting
single weak inequality gives one strict test, and negating the strict
test gives one weak test. Reversing the sign of a polynomial when
needed preserves the degree. This completes Theorem~\ref{thm:main}.

\section{One sphere for each block}
\begin{theorem}\label{thm:sphere}
For a fixed alternating prefix ending existentially, truth of a system
of quadratic equations remains complete when each block ranges over
one Euclidean unit sphere of input-dependent dimension. A single
nonnegative quartic equation suffices as well.
\end{theorem}
\begin{proof}
We first construct a polynomial surjection from $S^n\subset\R^{n+1}$
onto $I^n$ with a small bounded arithmetic description. Choose a
power of two $m\ge4\sqrt n$. Write $T_m$ for the Chebyshev polynomial
given by $T_m(\cos\theta)=\cos(m\theta)$. Repeatedly applying
$T_{2a}=2T_a^2-1$, starting with $T_1(x)=x$, evaluates $T_m$ in
$O(\log m)$ gates all valued in $I$. The map
\[
 (\xi_1,\ldots,\xi_{n+1})\longmapsto
 (T_m(\xi_1),\ldots,T_m(\xi_n))
\]
is onto. Indeed $T_m(0)=1$ and $T_m(\sin(\pi/m))=-1$, since $m$
is a multiple of four. Each target coordinate has a preimage of
magnitude at most $\pi/m$, and $n\pi^2/m^2<1$ leaves room for the
last coordinate.

Use these surjections for all blocks before the last one, choosing
the smallest qualifying powers of two. Evaluation gates are placed
in the final existential block, where their values are forced. This is
valid for universal and existential occurrences alike by surjectivity.
The last block now consists of bounded variables, including all the
gate outputs, constrained by quadratic equations. Pad their count
to a square $b^2$ with unused variables. For each such coordinate
$x_j$ substitute $b\xi_j$ and add the equation
\[
 b^2(\xi_j^2+\zeta_j^2)=1 .
\]
The $2b^2$ coordinates together lie on the unit sphere and every
allowed vector of $x_j$ admits this representation. All added
coefficients have polynomial bit size, and all equations remain
quadratic. The converse uses sphere equations as domain guards.
\end{proof}

Thus completeness persists even when each block ranges over a smooth compact connected manifold without boundary. The sphere construction
does not require evaluating trigonometric functions in the reduction.
The trigonometric identities certify surjectivity of integer gates.

\section{The exact number of scales for a compact exhaustion}\label{qq:depth}

The dimension in Theorem~\ref{thm:cover} is a worst-case bound.
A particular family may need fewer scales. We give an intrinsic count
and show that it is necessary even when the list of scales is chosen
with complete knowledge of the family. In this section the exponent
of the test radius is allowed to depend on the family.

Retain the compact, semialgebraic, nested sets $C_s\subseteq Y$
of Section~\ref{sec:cover} and assume that they cover $Y$.
Set
\[
 A_0=Y,\qquad A_{j+1}=L(A_j),\qquad
 L(A)=\bigcap_{0<s\le 1}\overline{A\setminus C_s},
 \qquad
 h(C)=\min\{j:A_j=\varnothing\}.
\]
The closures use the ambient topology. All $A_j$ are compact.
Thus $h(C)$ is the number of nonempty layers $A_j\setminus A_{j+1}$.
Call it the \emph{depth} of the exhaustion. Theorem~\ref{thm:cover}
gives $1\le h(C)\le\dim Y+1$. On the outermost layer the cutoff
for belonging to $C_s$ is locally uniform. Subsequent layers record
the same failure of local uniformity relative to what remains.

\begin{theorem}[Optimality for small scales]\label{qq:depththm}
There is an integer $K_0$ such that for every $K\ge K_0$, and every
sufficiently small $\tau>0$, the least $m$ permitting a covering
\[
 Y=\bigcup_{i=1}^m N_{s_i^K}(C_{s_i}),\qquad 0<s_i\le\tau,
\]
is $h(C)$. If $m<h(C)$, any proposed list, in any order and
with repetitions allowed, fails. The choice of how small $\tau$
must be can be made independently of $K\ge K_0$.
\end{theorem}

The order of the quantifiers is useful here. A single successful
exhaustion can always be tested using $h(C)$ scales by the nested
limit proof. For the converse, one must find a point surviving
several exclusions at once, even if successive scales are close.
We first give a uniform estimate on a compact layer.

\begin{lemma}\label{qq:move}
Suppose $A$ is compact semialgebraic and $L(A)$ is nonempty.
For any positive integer $b$ there exist an integer $e>b$ and
a positive $\sigma\le1$ such that for every $0<s\le\sigma$
and every $p\in L(A)$ there is a $q\in A$ with
\[
 \|p-q\|_\infty\le s^b,\qquad
 \dist_\infty(q,C_s)>s^e .
\]
\end{lemma}
\begin{proof}
Fix $s>0$ in the index range. For each $p\in L(A)$ take a $q_p$
in $A\setminus C_s$ at distance less than $s^b/2$ from $p$.
Its distance from the compact $C_s$ is positive. The same $q_p$
works for the displacement bound for all points in an open
neighborhood of $p$. A finite subcover gives a common positive
distance lower bound for this fixed $s$. The order of choices
just proved is
\[
 \ev_s\ev_w\ \forall p\in L(A)\ \exists q\in A\quad
 \|p-q\|_\infty\le s^b\ \land\ \dist_\infty(q,C_s)>w .
\]
The inner condition is semialgebraic, including when the distance
test is written by quantifying over $C_s$. Use
Lemma~\ref{lem:curve} with two free scales and a base $e$ larger
than $b$ and the eliminated degree. It substitutes $w=s^e$.
The universal quantifier over $p$ was placed inside the test
before elimination. This is why the resulting cutoff is uniform
over the entire layer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qq:depththm}]
The upper bound follows from the proof of Theorem~\ref{thm:cover}
stopped at the first empty layer. For the lower bound it suffices
to rule out lists of length $m=h(C)-1$, since shorter nonempty lists
can be padded with repetitions. If $h(C)=1$ the lower bound is
immediate. Sort any proposed list so that
$s_1\ge s_2\ge\cdots\ge s_m$.

Choose exponents independently of the list. Take $b_1=1$.
At step $i$ use Lemma~\ref{qq:move} for $A=A_{m-i}$ and
$b=b_i$ to get $e_i$, and set $b_{i+1}=e_i+1$.
Let $K_0=e_m+1$. Restrict $\tau$ to be smaller than all the
cutoffs of the lemma and smaller than $1/(2m+2)$.
Start with $p_0\in A_m$ and successively choose $p_i\in A_{m-i}$
such that
\[
 \|p_i-p_{i-1}\|_\infty\le s_i^{b_i},\qquad
 \dist_\infty(p_i,C_{s_i})>s_i^{e_i}.
\]
For every $j>i$, the later displacement is bounded by
$s_j^{b_j}\le s_i^{e_i+1}$. As a result
\[
 \dist_\infty(p_m,C_{s_i})
 > s_i^{e_i}(1-m s_i)>s_i^K
 \qquad(1\le i\le m).
\]
Here the first inequality uses the triangle inequality and the
second uses $K\ge e_i+1$. Thus $p_m$ defeats the whole list.
\end{proof}

\begin{remark}
There is a reason for increasing the exponent when asking about
the minimum possible list. On $[0,1]$ consider
$C_s=\{0\}\cup[s^b,1]$. The depth is two, because the only first
exceptional point is zero and it belongs to every $C_s$. One
neighborhood suffices for every $K\le b$. For $K>b$ the midpoint
of the missing interval is outside the neighborhood at every
sufficiently small scale. Thus the depth detects the eventual
number for large exponents. There is no universal exponent even
for intervals if the description of the family is unrestricted.
\end{remark}

\subsection{Strata, unions and products}

The depth admits a description by flags of closed sets which does
not refer to approximation. Say that the cutoff is locally uniform
on $S\subseteq Y$ if every $p\in S$ has a relatively open
neighborhood in $S$ contained in some $C_s$. A finite flag
\[
 Y=F_0\supseteq F_1\supseteq\cdots\supseteq F_b=\varnothing
\]
of closed sets is admissible if this condition holds on
$F_j\setminus F_{j+1}$ for every $j$. We may allow arbitrary
closed sets in the flag.

\begin{proposition}\label{qq:flag}
The shortest admissible flag has length $h(C)$. Every admissible
flag contains the canonical one term by term, in the sense that
$A_j\subseteq F_j$. In particular the minimum can be achieved by
a semialgebraic flag.
\end{proposition}
\begin{proof}
For a closed set $F$, the complement of $L(F)$ in $F$ consists
precisely of points with a locally uniform cutoff relative to $F$.
Each difference $F_j\setminus F_{j+1}$ is open in $F_j$. Hence
$L(F_j)\subseteq F_{j+1}$, and monotonicity of $L$ gives the
inclusions by induction. The flag of the $A_j$ is admissible by
the same characterization.
\end{proof}

For a product of two exhaustions $C_s\subseteq Y$, $D_s\subseteq Z$,
use $C_s\times D_s$ with the \emph{same} scale. Denote the two
canonical flags by $A_i$ and $B_i$, padding by empty sets as needed.
\begin{theorem}\label{qq:product}
The $j$th term of the product flag is
\[
 \bigcup_{i=0}^{j} A_i\times B_{j-i}.
\]
In particular
$h(C\times D)-1=(h(C)-1)+(h(D)-1)$.
If $Y$ is a finite union of closed semialgebraic sets $Y_i$,
the depth of its exhaustion is the maximum of the depths of
the restrictions to the nonempty $Y_i$.
\end{theorem}
\begin{proof}
On each restricted set the $C_s$ are nonempty for small enough $s$,
and we may discard an initial range of larger scales. For finitely
many closed sets $E_j$, the operator $L$ commutes with their union.
Indeed the closure of a finite union is the union of the closures.
For a point outside every $L(E_j)$, take the smallest of the finitely
many scales excluding it from the respective closures. By nesting
it is excluded at that common scale. This proves the union assertion
by induction.

For closed factors $E\subseteq Y$, $F\subseteq Z$, the complement
of $C_s\times D_s$ in $E\times F$ is the union of
$(E\setminus C_s)\times F$ and $E\times(F\setminus D_s)$.
Taking the closures and intersecting over scales gives
\[
 L_{C\times D}(E\times F)
 = (L_C(E)\times F)\ \cup\ (E\times L_D(F)),
\]
using the same common-scale argument. Iteration yields the formula
for the flag. The last nonempty term has index $h(C)+h(D)-2$.
\end{proof}

For example, take the product of $d$ copies of the interval example.
The $j$th set consists of the points with at least $j$ zero
coordinates. The count is $d+1$ even if the $d$ coordinates have
different exponents $b$. More generally, on a finite disjoint
union of products the largest \emph{sum} of the factor contributions
determines the scale count. Counting all coordinates in all components
together can substantially overestimate it.

\begin{proposition}[Continuous images]\label{qq:image}
Let $\pi:Y\longrightarrow Z$ be a continuous semialgebraic
surjection of compact sets. For the image exhaustion
$D_s=\pi(C_s)$ one has $h(D)\le h(C)$. If $C_s=\pi^{-1}(D_s)$
then equality holds, and each source flag term maps onto the
corresponding target term. If in addition $\pi$ is open, each
source flag term is the full inverse image of the target term.
\end{proposition}
\begin{proof}
For compact $E\subseteq Y$ we have
$L_D(\pi E)\subseteq\pi L_C(E)$. To see this, approximate a point
of the left side to within $1/j$ by a point of
$\pi E\setminus D_{1/j}$. Choose a lift in $E$. A subsequential
limit belongs to $L_C(E)$ by nesting and maps to the given point.
Induction gives the first claim. When $C_s=\pi^{-1}(D_s)$ the reverse inclusion
$\pi L_C(E)\subseteq L_D(\pi E)$ follows by continuity, since
each point of $E\setminus C_s$ maps into $\pi E\setminus D_s$.
This proves equality of the images at every stage and hence equality
of the depths. For an open continuous surjection
the closure of an inverse image equals the inverse image of the
closure. The extra inclusion follows by mapping each open neighborhood
to an open neighborhood of its image point. Under the stated
saturation hypothesis the complements defining $L$ on inverse images
are themselves inverse images, so the last assertion follows.
\end{proof}

Openness alone does not keep the depth from decreasing. Projection
of $\{0\}\cup[s,1]$ onto a point is a simple example with no
saturation. In contrast, saturation alone suffices for the
numerical equality. It may still leave a strict inclusion for
individual terms of the flags.

\begin{example}\label{qq:quotient}
Let $Z=[0,1]^2$ with the product of two copies of
$\{0\}\cup[s,1]$. Replace the origin by directions in the closed
positive quadrant, using the compact space
\[
 Y=\{(x,y,u)\in [0,1]^3:x(1-u)=yu\},\qquad
 \pi(x,y,u)=(x,y).
\]
Off the origin $u=x/(x+y)$, and over the origin every $u$ occurs.
For the inverse-image exhaustion the first exceptional set is
the inverse image of the axes. Indeed any neighborhood over
the origin contains points with positive sufficiently small
coordinates or points on an axis with the other coordinate
positive and small. At a nonzero point on an axis the other
coordinate can be perturbed away from zero. The second exceptional
set consists of the two endpoints over the origin. Only there
can nonzero points on an axis approach the exceptional fibre.
This example retains depth three while changing the flag.

The image of the two endpoints is the second exceptional set downstairs,
whereas the inverse image of that set is the whole interval over the origin.
\end{example}

\subsection{Computing the depth and testing a proposed bound}

The preceding theorems also permit a uniform interpretation in
families. Suppose $x$ varies in a semialgebraic base and all the
hypotheses on $Y_x,C_s(x)$, including coverage, hold fibre by fibre.
We use closures within each fixed fibre.

\begin{proposition}\label{qq:depthuniform}
The loci of any specified depth are semialgebraic. One can choose
a common exponent $K_0$ for all fibres in
Theorem~\ref{qq:depththm}, with a sufficiently small $\tau$ allowed
to depend on the fibre. For data given by polynomial sign formulas
with rational coefficients these assertions are effective.
\end{proposition}
\begin{proof}
Membership of $p$ in $A_{j+1}(x)$ is expressed by membership in
$A_j(x)$ and
\[
 \forall s\in(0,1]\quad\forall v>0\quad\exists q\quad
 q\in A_j(x)\setminus C_s(x),\qquad \|p-q\|_\infty<v.
\]
The extra membership test can be dropped because $A_j(x)$ is
closed. Iterate this formula up to the ambient dimension plus one.
Emptiness tests distinguish the depths. In Lemma~\ref{qq:move}
eliminate variables with $x$ retained as a tuple of free parameters.
The resulting degree bound controls the choice of $e$ before any
specialization. At most the ambient dimension many such choices
are needed for any one depth, and there are only finitely many
depths. Taking the largest resulting exponent proves uniformity.
Quantifier elimination computes the descriptions and bounds.
\end{proof}

The cutoff for $\tau$ really can depend on $x$. For $0<x\le1$ in the interval family put
$C_s(x)=\{0\}\cup[xs,1]$. Each fibre has depth two but for every
fixed $s>0$ and $K>1$ the inequality $xs/2\le s^K$ holds for
sufficiently small positive $x$. Thus at a proposed fixed scale
one neighborhood covers the interval in some of these fibres.
A compact base can be used by adjoining $x=0$ and taking the whole
interval at that parameter.

For a fixed integer $j$ the test $A_j=\varnothing$ has a useful
description by a game with $j$ rounds. Starting at a chosen point,
a challenger specifies a scale and a positive radius. The response
must move less than this radius, leave the compact set at the
announced scale and still be a legal starting point for all
remaining rounds. After zero rounds every point of $Y$ is legal.
The formula in the proof gives the exact set of legal starting
points by induction. Neither the radius nor the choice of scale
can be fixed in advance in this interpretation. When the input
family has fixed block complexity, each fixed $j$ gives a
fixed-block test of polynomial description length, since only
one copy of the shorter test occurs in the recursive formula.
The number of blocks here can depend on $j$. This observation
does not improve the uniform complexity bound for the main
reduction, which uses the dimension bound directly.

\section{Planar quartics with bounded coefficients}\label{qq:planar}

We next control the arithmetic and the interaction pattern of the
final polynomial. For a polynomial $P$ in the scalar coordinates
of all the blocks, its \emph{interaction graph} has one vertex
per coordinate. Two distinct vertices are adjacent when some
monomial with nonzero coefficient contains both variables.
Combining like terms is understood. This graph is different from
the incidence graph of a system, which is bipartite with variables
on one side and constraints on the other. A single equation may
have a star for its incidence graph and a complete interaction
graph.

The one-block literature includes the restricted arithmetic
of ETR-INV \cite{qqGallery} and the planar incidence construction
of Dobbins, Kleist, Miltzow and Rz\k{a}\.zewski
\cite[Theorem~2.1]{qqArea}. The planarization below uses an
averaging version of a linear crossover, related to planarization
of arithmetic circuits \cite[Lemma~9]{qqPlanar}. We will keep
the earlier moves of an alternating sentence unchanged, including
the whole range of universal inputs. This requirement makes
boundedness at every intermediate vertex important.

\begin{theorem}[Sparse normal form]\label{qq:sparse}
Fix any alternating prefix $\mathcal P$ of nonempty blocks.
Truth over closed cubes is $\mathcal P\R$-complete for a single
strict test $P<0$, even under the following simultaneous restrictions.
\begin{enumerate}
\item The interaction graph is planar of maximum degree three.
\item Total degree is at most four, each individual degree is at most
two, and no monomial involves more than three distinct variables.
\item All coefficients, including the constant term, are integers
of absolute value at most $4096$. The polynomial has linearly many
monomials in the number of scalar variables.
\item The reduction produces instances for which replacing the
strict test by the weak one gives the same truth value.
\end{enumerate}
Consequently the single weak test with the same restrictions is
complete as well. For a prefix ending existentially, the equation
version can use a sum of squares of quadratic polynomials with
the first three properties.
\end{theorem}

Here and below the degree bound on the interaction graph is
unrelated to the total degree of a polynomial. In particular, a
variable in a quadratic factor can occur twice in its square without
creating a new graph neighbor. We first build an equation system,
then arrange that squaring it gives the desired graph.

\subsection{A bounded arithmetic alphabet}

\begin{lemma}\label{qq:alphabet}
Any system of polynomially many quadratic equations with binary
integer coefficients on a closed cube can be replaced by a
polynomial-size system of the following equations on a larger
closed cube. The allowed equations are
\[
 x=1,\quad x=0,\quad x=y,\quad x=-y,\quad
 z=xy,\quad 2z=x+y.
\]
The equation $x=1$ is used at most once. For each original input
the system has an extension exactly when the original equations
hold. The added values can be uniquely prescribed on a satisfying
input.
\end{lemma}
\begin{proof}
Use a single shared variable for one, and a shared zero. Evaluate
monomials directly, with a sign change when needed. Take an
equation $\sum_{i=1}^m a_i u_i=0$ with monomial values $u_i$.
Choose $L\ge1$ so that $|a_i|<2^L$. For the binary digits
$\epsilon_{ij}$ of the absolute value, least significant first,
form
\[
 c_{i0}=0,\qquad
 c_{i,j+1}=\frac{c_{ij}+\epsilon_{ij}\operatorname{sgn}(a_i)u_i}{2}
 \quad(0\le j<L).
\]
The second input of the average is a wire chosen at construction
time from $0,u_i,-u_i$. Induction gives $c_{iL}=a_i u_i/2^L$.
Pad the list by zeros to the next power of two and take its
balanced average. Testing the resulting coordinate against zero
is equivalent to the given equation. An empty list can simply
be discarded.

Every computed quantity lies in $I$, with no bound required on the
unnormalized sum. The assignments are forced by the equations in
their order of construction, and the final tests introduce no
further choices. The number of operations is linear in the number
of monomial factors and the chosen digit lengths summed over all
terms, up to the shared constants and padding. In particular it
is polynomial in the given description length.
\end{proof}

A coefficient may be an arbitrary integer originally, so it matters
that all the normalizations take place before the strict inequality
is introduced. They do not preserve a numerical tolerance for an
incorrect assignment. We obtain a tolerance for the new system
only after all its exact equivalences have been established.

\subsection{Crossings, copies and the primal graph}

\begin{lemma}\label{qq:graph}
The system in Lemma~\ref{qq:alphabet} has a polynomial-size
extension by scalar variables in $I$ and equations $q_j=0$
with the following properties.
\begin{enumerate}
\item Each $q_j$ has degree at most two and is affine in each
variable separately. It has at most three variables and coefficient
absolute sum at most four. At most one $q_j$ has a constant term.
\item Each variable occurs in at most three equations. The graph
formed by making the variables of each equation a clique is planar
of maximum degree three.
\item Projection gives precisely the original solution set.
Every original solution extends uniquely.
\end{enumerate}
The assertions about extensions hold over the original coordinates
regardless of which of them occur in the same equation.
\end{lemma}

\begin{proof}
Draw the variable--constraint incidence graph, using an individual
edge for each appearance in a constraint, including repeated
appearances. Each incidence edge carries the value of its variable.
A drawing with only pairwise transverse crossings and a polynomial
number of crossings can be constructed by assigning distinct
horizontal tracks to the edges and separate vertical tracks to
the ends. More explicitly, put disjoint boxes for the vertices
on a horizontal row. Give each end its own slot on the top of
its box. Route an edge vertically to its private height, across
at that height and down to its other slot. Inside each box fan
the ends into the common vertex. There are at most a constant
times the square of the number of ends many crossings.
No crossing occurs at a bend.

At a crossing use four distinct terminals $a,b,a',b'$ in that
cyclic order, where $a,a'$ are opposite and so are $b,b'$.
Add $c$ and impose
\begin{equation}\label{qq:cross}
 2c=a+b,\qquad 2c=b+a',\qquad 2c=a+b'.
\end{equation}
These equations force $a'=a$, $b'=b$, and admit the unique bounded
choice $c=(a+b)/2$ for all inputs. One may reverse the orientation
of either original wire. The incidence graph fits in a disk with
the prescribed terminals. To see this, start with the triangle
on $a,b,c$ and attach triangles on $b,c,a'$ and $a,c,b'$ on the
outside along the indicated edges. The outside order, omitting
$c$, is $a,b,a',b'$. Put a constraint vertex inside each triangle
and join it to its three corners, then erase the triangle edges.
This constructs the required incidence drawing.

Subdivide the pieces between consecutive crossings or original
vertices into equality wires. Use distinct variables for the
incidences entering a constraint, even for two copies of the
same input. All wires preserve their endpoint values by
\eqref{qq:cross}. Thus the graph has become planar and the
new values are uniquely determined whenever the old ones are
specified consistently. This argument uses only the equations on
each crossing. It does not need an acyclic ordering of a graph
in which both wires are processed at the crossing.

Now replace each constraint vertex of arity $j\le3$ by a small
disk with $j$ distinct variable ports. The equation is imposed
on those local variables. Draw its complete graph in the disk,
using the boundary order of the ports. Connect each port by a
single equality edge along its incidence path to the original
variable region. In a variable region of degree $b$ use a tree
of equality edges, of maximum degree three, joining the $b$
ends in their given order. Such a tree is obtained, for example,
by a path along the inside boundary with one end attached at
each successive vertex. Keep the variable itself at a chosen
vertex of the path. Isolated variables can remain isolated.
This construction can also be performed for the variables of
the crossing displays. If a binary equality node was used in
routing, it can be treated as a two-port disk.

A port now has at most two neighbors in its disk and one outside.
A tree vertex is incident only with its equality edges. Thus every
variable occurs in at most three equations. A repeated operand
of a product has become two distinct ports with equal values.
The product is therefore separately affine. The largest absolute
coefficient sum is four, for an averaging equation. The only
constant term comes from the shared unit. The tree equations and
port copies force precisely the old values on their components.
All replacements use polynomially many edges and vertices and
preserve the original projection and uniqueness.
\end{proof}

Let $F=\sum_j q_j^2$. The graph of $F$ is a subgraph of the
one in Lemma~\ref{qq:graph}, since each monomial comes from a
single squared equation before like terms are combined. Each
square contributes at most $16$ in absolute coefficient sum.
For a nonconstant monomial, fix one of its variables. It occurs
in at most three equations, so the coefficient has absolute value
at most $48$. The constant coefficient is at most one. The number
of equations is at most three times the number of coordinates
after deletion of vacuous equations, and each square has bounded
support. This proves the equation assertion of
Theorem~\ref{qq:sparse} by applying Theorem~\ref{thm:main} and
placing all new variables in the final existential block.

\subsection{A contracting chain with two-sided sign separation}

The chain in \eqref{eq:strict} uses one large coefficient to pay for
possible propagation of error. Here we choose a contracting recurrence.
Splitting a square into two input ports will keep individual degrees
small, and the split itself will also be protected against small errors.

For $h\ge1$ use mutually fresh variables in $I$ and the polynomial
\begin{align}
 E_h={}&(16b_0-1)^2 \notag\\
 &+\sum_{i=0}^{h-1}\big[
 (16b_{i+1}-u_iv_i)^2+
 16^2\big((z_i-b_i)^2+(u_i-z_i)^2+(v_i-z_i)^2\big)\big],
 \label{qq:chain}\\
 W_h={}& E_h-b_h^2 .\notag
\end{align}
The zero of $E_h$ is unique, with $b_i=d_i$ and
$u_i=v_i=z_i=d_i$ for $i<h$, where
\[
 d_0=1/16,\qquad d_{i+1}=d_i^2/16,\qquad
 d_i=16^{-(2^{i+1}-1)} .
\]
In particular $d_h$ is positive and doubly exponentially small.
The variable graph of each step consists of the edge $b_i z_i$,
the two edges from $z_i$ to $u_i,v_i$, and the triangle
$u_i,v_i,b_{i+1}$. These pieces have planar drawings connected
at their end vertices. The two triangle neighbors of $b_{i+1}$
leave room for just one edge to $z_{i+1}$. The total degree is
four and the individual degrees are at most two.

\begin{lemma}[Control of the negative term]\label{qq:contract}
For any point of the closed cube,
\[
 W_h\ge -2d_h^2 .
\]
At the exact assignment $W_h=-d_h^2$. If $W_h\le0$, then
$b_h\ne0$ and $|b_h-d_h|\le |b_h|/8$.
\end{lemma}
\begin{proof}
Suppose $E_h\le b_h^2$ and set $w=|b_h|$.
We have $|b_0-d_0|\le w/16$, and
$|u_i-b_i|,|v_i-b_i|\le w/8$. With $e_i=|b_i-d_i|$,
the product difference estimate on $I$ gives
\[
  e_{i+1}
  \le \frac{w+|u_i-d_i|+|v_i-d_i|}{16}
  \le \frac{5w}{64}+\frac{e_i}{8}.
\]
It follows that $e_i\le w/8$ throughout. In particular $w=0$
is impossible since $d_h>0$. We have $w\le 8d_h/7$, so
$W_h\ge-w^2\ge-64d_h^2/49$. For $W_h>0$ the desired lower
bound is automatic. Substitution gives the stated negative value.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{qq:sparse}]
Consider a prefix ending existentially and use the sparse equation
$F=0$ already obtained. Apply Lemma~\ref{lem:sample} to the
sentence $B(t)$ with matrix $F\le t$ and let
$\delta=2^{-2^h}$ be the resulting cutoff, with $h\ge1$.
As before, closedness gives $B(0)\Longleftrightarrow B(\delta)$.
Take the new matrix to be the single polynomial
\[
 P=F+W_h
\]
tested against zero. The chain variables belong to the last block.
If $B(0)$ holds, following the original winning choices and using
the exact chain makes $P=-d_h^2$. If $B(0)$ fails, $B(\delta)$
fails as well, so the universal choices witnessing its negation
force $F>\delta$. No choices of chain variables can avoid
$P>\delta-2d_h^2>0$. The last inequality follows directly from
the displayed formula for $d_h$. In either case the same sentence
results for the two comparisons.

The chain uses a disjoint set of coordinates. Each occurs in
at most three residuals, the absolute coefficient sum of any
one residual is at most $32$, and $-b_h^2$ adds at most one
to a coefficient. The combined constant term is at most two.
This gives the claimed coefficient bound. Expanding the squares
requires only linear size in the variable count. For a last
universal block start from the negated sentence, apply the
construction and negate the polynomial as well as dualizing the
prefix. The strict and weak versions interchange and agree on
all reduced instances. Membership follows by using the cube
guards in unrestricted formulas.
\end{proof}

\section{Values, error bounds and finite precision}\label{qq:values}

A convenient way to compare the normal forms is to keep track of
the real number at which the answer changes. For a prefix with
domains $X_i$ and a scalar payoff $P$ write
\[
 V(P)=\underset{x_1\in X_1}{T_1}\ \underset{x_2\in X_2}{T_2}\ \cdots
 \underset{x_k\in X_k}{T_k}\,P(x_1,\ldots,x_k),
 \qquad
 T_i=\begin{cases}\min& Q_i=\exists,\\
                    \max& Q_i=\forall.
       \end{cases}
\]
The outermost operation acts last. The players observe all previous
choices. Assume for the moment that the $X_i$ are nonempty compact
metric spaces and $P$ is continuous. We allow additional parameters
in a compact space $X$ and write $V(P)(x)$ when they are present.
All domains of quantified variables are fixed independently of $x$
and of the preceding moves.

\begin{lemma}\label{qq:valueslemma}
The intermediate value functions are continuous and all extrema
are attained. The sentence with matrix $P\le t$ holds exactly
when $V(P)\le t$, and the same assertion holds throughout with
strict inequality. For payoffs on the same product one has
\[
 \|V(P)-V(H)\|_\infty\le\|P-H\|_\infty.
\]
Any common modulus for the variation of $P$ in its parameters,
uniform over all plays, is also a modulus for $V(P)$.
\end{lemma}
\begin{proof}
Taking a minimum or maximum is monotone and commutes with adding
a constant. Apply these two facts to the inequalities
$H-c\le P\le H+c$ with $c=\|P-H\|_\infty$. They prove the
estimate for a single operation and hence for any composition.
Taking $H$ to be a second parameter slice proves the modulus
assertion. Applied at successive stages, uniform continuity and
compactness now give continuity and attainment from the innermost
operation outwards. The threshold statements follow by induction.
For example, the maximum of a continuous function which is
strictly less than $t$ at every point of a compact set is itself
strictly less than $t$.
\end{proof}

A minimizing player can guarantee the value as an upper bound
by choosing an attaining move at every history at which that player
moves. The maximizing player has the corresponding lower guarantee.
Neither player needs any regularity of the choices as a function of
history for this conclusion. In the semialgebraic case one may use
lexicographically first optimizers, since the set of optimizers in
each fibre is compact and the rule is first-order definable. Such a
rule may be discontinuous. For example, minimizing $xy$ over
$y\in I$ after observing $x\in I$ forces opposite endpoints on the
two sides of zero. Its value $-|x|$ remains continuous.

\subsection{Distance to a true instance}

For compact semialgebraic domains and a continuous semialgebraic
payoff the value is semialgebraic. Indeed its weak sublevel sets
with the level kept as a parameter are defined by the quantified
inequality above. Its graph is the difference of the weak and
strict sublevel relations. Write
\[
 v(x)=V(P)(x),\qquad S=\{x\in X:v(x)\le0\},
 \qquad v_+(x)=\max(v(x),0).
\]
We take $X$ in Euclidean space and distances in the maximum norm.
The following form of a semialgebraic error bound uses the same
two-scale argument as the normal form. For general effective
{\L}ojasiewicz inequalities and bounds in terms of the degrees
of the input polynomials see Basu and Mohammad-Nezhad \cite{qqError}.

\begin{proposition}\label{qq:error}
If $S\ne\varnothing$, there exist an integer $D\ge1$ and $M>0$
such that
\[
 \dist_\infty(x,S)^D \le M v_+(x)\qquad (x\in X).
\]
For polynomial data over the rationals the constants are effective.
If all domains are cubes and $P$ is a bounded-degree integer polynomial
in a fixed number of blocks, one may choose $D$ with polynomial
binary length. This also applies when the number of free parameter
coordinates grows with the input.
\end{proposition}
\begin{proof}
Consider the two-scale sentence
\[
 \forall x\in X\quad
 \big(v(x)\le t\ \Longrightarrow
 \exists y\in X\ [v(y)\le0\ \land\ \|x-y\|_\infty\le s]\big).
\]
It holds for every $s>0$ and sufficiently small positive $t$.
Otherwise there are $x_i$ at distance greater than $s$ from $S$
with $v(x_i)\le 1/i$. A limit point belongs to $S$ and is at
distance at least $s$, a contradiction. The sentence is therefore
true in the order $\ev_s\ev_t$. By Lemma~\ref{lem:curve} we can
take $t=s^D$ for all $0<s\le r$ with suitable $D$ and $r>0$.
If $0<v(x)\le r^D$, use $s=v(x)^{1/D}$ to get the inequality
with $M=1$. For larger positive values use
$M=\max(1,(\operatorname{diam}X/r)^D)$, and on $S$ the left
side vanishes.

Elimination followed by univariate root isolation gives rational
$r$ and an upper bound on the diameter for rational input data.
For the length assertion, expand the two value comparisons directly
by Lemma~\ref{qq:valueslemma}. There is one extra universal and
one extra existential block besides the two copies of the original
prefix, with the first copy dualized for the implication. The
distance condition is linear. Eliminating down to $s,t$ thus has
a degree bound singly exponential in a polynomial of the input
length, by the fixed-block estimate used in Lemma~\ref{lem:sample}.
An integer larger than this bound suffices for $D$.
\end{proof}

The dependence on dimension in this argument is necessary. Even
with one free real parameter $t\in I$ and a single minimizing block
consider
\[
 v(t)=\min_{y\in I^m}
 \left[(y_1-t^2)^2+
 \sum_{i=1}^{m-1}(y_{i+1}-y_i^2)^2+y_m^2\right].
\]
Here $S=\{0\}$ since an attained zero would force $y_i=t^{2^i}$
and $y_m=0$. Making all recurrence equations exact shows
$v(t)\le |t|^{2^{m+1}}$. Hence $D<2^{m+1}$ is impossible for
any finite $M$. The payoff has degree four and its interaction
graph is a path. Alternatively, regarding all the $y_i$ as free
parameters gives the same lower bound along the curve of exact
recurrences. An estimate based only on the visible dimension of the
parameter $t$ would miss the first example.

The application to a tolerance test has a useful asymmetry. If
$P$ is $L$-Lipschitz in the parameters then
\[
 \{x\in X:\dist_\infty(x,S)\le r\}
 \subseteq \{x\in X:v(x)\le Lr\}
 \subseteq \{x\in X:\dist_\infty(x,S)\le (MLr)^{1/D}\}.
\]
The first inclusion passes from a nearby winning parameter to a
relaxed inequality by reusing its strategy. The second gives a
nearby winning parameter from a relaxed inequality. It need not
give a nearby strategy, as discontinuous optimizing choices already
suggest. The power loss can arise even where exact optimizing
choices at the true parameter are unique.

\subsection{Separation at a scalar threshold}

The constants for a single fixed threshold admit a simpler
description. Let $P$ be an integer polynomial of fixed degree,
of input length $N$, on a product of cubes with a fixed prefix.
There is an efficiently computable polynomial bound $a(N)$ such that
\begin{equation}\label{qq:separation}
 V(P)=0\quad\text{or}\quad |V(P)|>2^{-2^{a(N)}} .
\end{equation}
In fact apply Lemma~\ref{lem:sample} to the two tests $V(P)\le t$
and $-V(P)\le t$. The latter uses the dual prefix with payoff $-P$.
For a positive value one test fails for every sufficiently small
$t$, so it fails at the common sample. A negative value is handled by
the other test. Clearing denominators permits a rational threshold
as well, by including their bit lengths and their effect on the
scale. The argument uses polynomial space to describe the exponent
in iterated form, without writing the sample as an ordinary rational.

In the opposite direction, the pure minimization of $W_h$ in
\eqref{qq:chain} gives
\[
 -2d_h^2\le V(W_h)\le-d_h^2.
\]
This example has $4h+1$ variables. Both the degree and the
coefficients are bounded independently of $h$. On a dyadic grid
of step $2^{-b}$, a point with nonpositive payoff would require
\[
 0<|b_h|\le 8d_h/7,
 \qquad 2^{-b}\le8d_h/7
\]
by Lemma~\ref{qq:contract}. Thus the number $b$ of fractional bits
must grow at least as $4(2^{h+1}-1)-\log_2(8/7)$. This proves an
exponential precision requirement for dyadic witnesses in a sparse
strict problem. It is specific to explicit coordinates. A short
arithmetic description of the exact chain is already available.

\begin{corollary}\label{qq:tiny}
Fix a prefix $\mathcal P$. Consider the sign problem on the
polynomials of Theorem~\ref{qq:sparse} with an additional unary
integer $a$, under the promise $|V(P)|\ge 2^{-2^a}$.
The problem is $\mathcal P\R$-hard by reductions whose outputs
always obey the promise, and has a $\mathcal P\R$ decision
procedure on promised inputs.
\end{corollary}
\begin{proof}
Use the reduction of Theorem~\ref{qq:sparse} with $a=h+4$.
On the negative side the value is at most $-d_h^2$ and on the
positive side it is at least $\delta-2d_h^2\ge d_h^2$, before
duality. Since $d_h^2=2^{-8(2^{h+1}-1)}$, the margin is sufficient.
Membership on promised inputs uses the strict sign test directly.
\end{proof}

The distinction between a succinct tolerance and an explicit binary
one affects the complexity of the corresponding promise problems.
We give the complementary result below, including a construction that
keeps the sparse interaction graph.

\section{A constant gap on planar quartics}\label{qq:gap}

For an alternating prefix $\mathcal P$ of $k$ blocks let
$\mathcal B(\mathcal P)$ denote $\Sigma_k^{\rm P}$ or
$\Pi_k^{\rm P}$ according as the first block is existential or
universal. We use the characterization by alternating polynomially
many Boolean bits in the indicated blocks followed by a polynomial-time
test \cite{qqStock,qqWrath}. A promise problem is complete here if
some language in the stated class separates its positive from its
negative inputs and every language in the class reduces to it with
all outputs satisfying the promise. This convention imposes no
difficulty requirement on deciding the promise itself.

\begin{theorem}\label{qq:gaptheorem}
Given a fixed-degree rational polynomial $P$ on a product of cubes
and a positive binary rational $\epsilon$, distinguish
\[
 \text{yes: } V(P)\le-\epsilon
 \qquad\text{from}\qquad
 \text{no: } V(P)\ge\epsilon.
\]
For fixed $\mathcal P$ this problem is complete for
$\mathcal B(\mathcal P)$ when the degree bound is at least four.
For a prefix supplied as part of the input it is
$\mathrm{PSPACE}$-complete. Both hardness statements hold already
for $\epsilon=1$ and quartics with integer coefficients of absolute
value at most $10^9$, individual degrees at most two, at most three
variables per monomial and planar interaction graph of maximum
degree three. There are only linearly many monomials on these
instances.
\end{theorem}

A binary rational in this statement is given by an explicit numerator
and positive denominator. For the upper bound there is a close
connection with bounded $\delta$-decision procedures
\cite{qqGAC}. We give a direct estimate because it also quantifies
the loss for strategies, and because the lower bound uses the
additive scale of the single polynomial. A different approximation
question asks how large a fraction of a system of real constraints
can be exactly satisfied, as in work of Stade \cite{qqStade}.
A lower bound on one residual in a large system will be enough for
the additive gap here. It would not give a constant fraction of
violated constraints.

\subsection{Simultaneous rounding of all blocks}

Write
\[
 P(z)=\sum_\alpha a_\alpha z^\alpha,\qquad
 L=\sum_\alpha |a_\alpha|\,|\alpha|_1 .
\]
On the whole cube $P$ is $L$-Lipschitz in the maximum norm,
by changing one factor at a time in each monomial. Let $V_b(P)$
be the value with each coordinate restricted to multiples of
$2^{-b}$ in $I$. Then
\begin{equation}\label{qq:grid}
 |V(P)-V_b(P)|\le L2^{-b}.
\end{equation}
Indeed round coordinates independently by a fixed nearest-grid
map $r$ which fixes grid points. Replace $P$ on the full domain
by $P\circ r$. The replacement is uniformly within $L2^{-b}$,
and its value is exactly the grid value because every grid point
is realized. The monotonicity argument of
Lemma~\ref{qq:valueslemma} still works for this discontinuous
payoff, since its intermediate extrema are over finite ranges.
In particular the error does not acquire a factor equal to the
number of alternating blocks.

There is also a strategy interpretation of the estimate. A player
using an optimal grid strategy may round each observed opponent
move as it arrives, feed the resulting history to the strategy,
and play its suggested grid move on the original board. The two
terminal payoffs then differ by at most $L2^{-b}$. This player
can guarantee a result within $2L2^{-b}$ of the continuous value.
The size of a table describing a grid strategy can be exponential
or larger. The decision argument below only needs to quantify
individual moves.

Choose $b\ge0$ with $L2^{-b}<\epsilon$, taking $b=0$ for $L=0$.
Such a $b$ is polynomially bounded in the usual explicit encoding.
Each coordinate can be represented by $b+2$ bits encoding a signed
integer in $[-2^b,2^b]$ divided by $2^b$, with excess codes mapped
to zero. This is surjective for both universal and existential
blocks. The polynomial has fixed degree and can be evaluated exactly
in polynomial time on the chosen rationals. Comparing the grid payoff
to zero with the given Boolean prefix therefore decides correctly
under the promise. For an unbounded number of blocks a depth-first
traversal reuses space after each branch and uses polynomial space.
This proves both upper bounds.

\subsection{Representing Boolean moves by continuous choices}

For the lower bound use quantified Boolean circuit truth. Fixed
prefix hardness follows directly by unrolling the polynomial-time
predicate in the Boolean characterization. With no bound on the
prefix length, quantified Boolean formulas already suffice
\cite{qqQBF}. Consider first a prefix ending existentially. Use
AND and NOT gates and a shared unit signal, with coordinates in
$I$ throughout. We will build residual polynomials $q_j$ having the
following two properties for $\eta=1/1000$.
\begin{enumerate}
\item A winning existential player in the Boolean game can force
every residual to be zero in the continuous game.
\item A winning universal player in the Boolean game can force
at least one residual to have absolute value at least $\eta$ in
the continuous game.
\end{enumerate}
Only the original moves have to be made at their original times.
All additional variables go in the last existential block. We refer
to a coordinate intended to carry the Boolean value zero or one
as a bit coordinate. Being so designated does not put any domain
restriction on that coordinate.

An existential input is itself a bit coordinate. A universal input
is a full real coordinate $x\in I$. Give this input a local device
with a bit output $y$ and additional real variables $w,w',t,t'$.
Use the four residuals
\begin{equation}\label{qq:universal}
 w-2xy+x,\qquad w-w',\qquad w'-tt',\qquad t-t'.
\end{equation}
For any $x$ take $y=1$ at $x\ge0$ and $y=0$ otherwise. With
$w=w'=|x|$ and $t=t'=\sqrt{|x|}$ all equations hold. At $x=0$
either bit would work. At $x=1$ or $x=-1$ the sign is forced
even under small perturbations, as quantified below. The choice
at zero can be fixed once for purposes of simulating any strategy.

For gate inputs $a,b$ and output $z$ use $z-ab$ for AND, and
$a+z-e$ for NOT, where $e$ carries the shared unit. A single
residual $e_0-1$ sets the unit at its source. The output of the
circuit is required to equal the unit by a wire. Constants zero
can be produced by negating the unit. All variables routed between
the devices, input sources and gates are bit coordinates. The
continuous input $x$ and the remaining real coordinates in
\eqref{qq:universal} stay inside the device at the corresponding
input vertex.

\subsection{Protecting a signal along arbitrarily long wires}

Draw the graph as in Lemma~\ref{qq:graph}, making crossings only
between bit wires. At a crossing use \eqref{qq:cross} with four
bit terminals. Its center $c$ is a real coordinate. As in that
lemma, split the occurrences into separate ports with trees of
equalities, preserving the designation of each copied variable.
At the center of a crossing there are only three occurrences of
$c$. Use a single central vertex with three equality edges to its
three ports. Any two copies of $c$ thus have graph distance at
most two along equality edges.

There is no need to split the internal variables of
\eqref{qq:universal}. They give a triangle $x,y,w$, an edge
$ww'$ and a triangle $w',t,t'$, with $tt'$ already an edge of
that triangle. The bit terminal $y$ has room for one external
edge. The original universal coordinate is the $x$ in the first
triangle. Keep an original existential coordinate at a vertex of
the corresponding bit tree and retain its old position in the
prefix. A unit source can be a leaf with the unit test at that leaf.
Each gate port has a distinct coordinate and one outgoing equality
edge. Arrange that every bit vertex touches at least one equality
edge between bits. This can be done using individual stubs from
ports to trees, and a duplicate leaf for an unused input. If a
bit wire has several branches, treat all edges of its branching
tree as bit equalities. This description includes the ports and
branching trees of the bit terminals at crossings.

For each bit equality edge with endpoints $p,q$ use both
\begin{equation}\label{qq:bit}
 p-q,\qquad p(1-q)
\end{equation}
as residuals, orienting the edge arbitrarily. No new graph edge
is created. These residuals vanish for equal genuine bits.
Testing just one end of a long wire for integrality would allow
many small errors to add up to a change of bit. The repeated
test in \eqref{qq:bit} avoids that possibility.

\begin{lemma}\label{qq:roundbits}
If all the residuals have absolute value less than $\eta$,
nearest-bit rounding gives correct Boolean gate and wire values,
with output one. On every universal input equal to $1$ or $-1$,
the rounded bit equals the bit encoded by its sign.
\end{lemma}
\begin{proof}
By \eqref{qq:bit},
\[
 |p(1-p)|\le |p(1-q)|+|p|\,|q-p|<2\eta .
\]
At least one of $|p|$ and $|1-p|$ is at least $1/2$, so $p$ is
within $4\eta$ of a bit and $q$ within $5\eta$ of the same bit.
These intervals are disjoint for different bits. Thus every bit
vertex has a unique rounding and equality propagates without any
length dependence. The unit rounds to one.

For AND the error in the product compared with the product of
the rounded inputs is bounded by $10\eta$, since the factors lie
in $I$. The rounded equation has an integer residual of absolute
value at most $16\eta<1$. The same bound holds for NOT.
At a crossing each of the three occurrences of twice the center
differs from the appropriate sum of two rounded terminals by less
than $11\eta$. The doubled centers differ by at most $4\eta$.
Consequently each of the second and third rounded sums differs
from the first by less than $26\eta<1$. They are integers, so they
agree and both opposite pairs of terminals have equal rounded
values.

Finally $tt'\ge t^2-\eta\ge-\eta$ in the input device. Hence
$w>-3\eta$. On an endpoint input a wrong rounded bit would give
$(2y-1)x\le-1+10\eta$ and therefore $w<-1+11\eta$. This is
impossible. The output wire forces the circuit output to round to
one, which proves all the claims.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{qq:gaptheorem}]
On a true Boolean instance the existential player interprets earlier
universal inputs by their signs, consistently assigning one at
zero. Play genuine bits according to the winning Boolean strategy.
At the end all universal devices can be filled as above and every
bit wire, including the output wire, can be filled consistently.
Use the exact averages at crossings. Every residual vanishes.
In particular the strategy for earlier existential inputs only uses
the universal coordinates already observed, although the devices
are filled at the end.

On a false instance the universal player interprets the original
existential input coordinates by nearest-bit rounding, breaking a
tie arbitrarily. Play the corresponding Boolean counterstrategy by
choosing endpoint inputs. If the final existential choices made
every residual smaller in absolute value than $\eta$,
Lemma~\ref{qq:roundbits} would give a satisfying circuit on precisely
that Boolean play. The counterstrategy excludes this. It follows
that $\sum_j q_j^2$ is at least $\eta^2$ against this strategy.
Now use
\[
 P=2\cdot 10^6\sum_j q_j^2-1.
\]
The two guarantees are at most $-1$ and at least $1$ as desired.

All residuals have absolute coefficient sum at most four and
are separately affine on at most three distinct coordinates.
A vertex of a bit tree is incident to at most six residuals by
the two tests per edge. A port has at most one gate test and
two wire tests. A unit leaf and every internal real vertex satisfy
the same bound of six. A nonconstant coefficient in the sum of
squares has absolute value at most $6\cdot16$. Only the unit
source contributes a constant. Scaling thus preserves the stated
coefficient bound. The graph is planar of maximum degree three
by the disk construction and the explicit input devices. There
are linearly many local residuals and consequently at most linearly
many terms. For a prefix ending universally, apply the same reduction
to the dual Boolean game with negated circuit output, then dualize
all real blocks and negate the polynomial. The value changes sign.
All transformations have polynomial size, including when the
prefix length is part of the input.
\end{proof}

For instance, with a single minimizing block this construction
gives a nonnegative quartic whose minimum is either zero or at
least $10^{-6}$ before the final affine rescaling. Both the bound
on individual degrees and the gap survive a long sequence of
crossings because the only real signal transmitted inside a
crossing has bounded path length. The exact planarization of
Theorem~\ref{qq:sparse} permits long paths of real signals and
needs the separate small-scale argument. Thus one cannot infer
the explicit-gap lower bound simply by applying that theorem
to Boolean circuits.

\section{One compact domain per block for strict comparisons}
\label{qq:domains}

A unit sphere has no independent Cartesian factor to accommodate
a chain of small constants. To add a strict comparison to the
equation result of Theorem~\ref{thm:sphere}, we reserve part of
the final block for nonnegative coordinates of small total mass.
This also works for a simplex, where a coordinate may be zero
but cannot be negative.

For each $n\ge1$ consider one of the following families in $\R^n$.
\[
 \Delta_n=\{z\ge0:\textstyle\sum_i z_i=1\},\qquad
 B_{p,n}=\{z:\textstyle\sum_i |z_i|^p\le1\},\qquad
 S_{p,n}=\{z:\textstyle\sum_i |z_i|^p=1\},
\]
with $p\ge1$ a fixed integer. The index denotes the number of
coordinates, so $\Delta_n$ has dimension $n-1$.

\begin{theorem}\label{qq:domainsthm}
For any fixed alternating prefix, choose independently one of
these families for each block. With input-dependent coordinate
counts, a single quartic strict inequality on the indicated
domains is complete for the corresponding real class. A weak
inequality works as well. For a last existential block a system
of quadratic equations, or one sum of their squares equal to
zero, also suffices.
\end{theorem}

We separate two properties of the domains. The first concerns
reading a choice as a move in a cube. The second concerns writing
several auxiliary values inside a single final block.
For all three families $D_n\subseteq I^n$, any vector of $n-1$
nonnegative coordinates of sum at most one can be completed by
a last coordinate to a point of $D_n$. For a simplex use the
remaining mass. For a ball use zero, and for a sphere take the
nonnegative $p$th root of the remaining $p$th power sum.
The following decoding uses just this property.

\begin{lemma}\label{qq:decode}
There is a polynomial surjection $D_{m+1}\longrightarrow I^m$
given by a polynomial-size arithmetic circuit with rational
coefficients, quadratic gates and all intermediate values in $I$.
The gate values are uniquely determined by the input.
\end{lemma}
\begin{proof}
Choose a power of two $M\ge4m$ with $M<8m$. On coordinate $z_i$
start with $1-z_i^2$ and iterate $u\mapsto 2u^2-1$ exactly
$\log_2 M$ times. Each operation maps the required interval into
$I$. For $0\le\theta\le\pi/M$ take
$z_i=\sqrt{1-\cos\theta}$. Its output is $\cos(M\theta)$ by
angle doubling. Thus every desired coordinate can be achieved
with
\[
 0\le z_i\le\frac{\pi}{\sqrt{2}M}\le\frac1m,
\]
using $1-\cos\theta\le\theta^2/2$. The choices for $m$ outputs
have sum at most one and admit the claimed completion. The
trigonometric parametrization proves existence only. The decoding
circuit itself uses integer coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qq:domainsthm}]
Suppose the last block is existential. Take the quadratic equation
normal form on cubes. Decode every earlier block by
Lemma~\ref{qq:decode} and impose its gate equations in the last
block. For the moment leave that last block a cube. This works
also when an earlier block is universal. All its points decode
into the old cube, each old point has a preimage, and the decoded
move depends only on that block. In the matrix, existentially
quantifying all gate values recovers exactly the old predicate
on the decoded moves by uniqueness. Induction outwards through
the prefix then proves truth equivalence.

Let $r_1,\ldots,r_\ell$ denote all last-block cube variables,
including the gate values. Use $2\ell$ new coordinates $a_i,c_i$,
decode
\[
 r_i=8\ell a_i-1,\qquad h_i=8\ell c_i-1,
 \qquad r_i^2+h_i^2=1 .
\]
Here $r_i,h_i$ are affine expressions. The new equations force
$r_i\in I$ even when an $a_i$ can be negative or as large as one.
Every legal $r_i$ can conversely be realized using
$h_i=\sqrt{1-r_i^2}$. The required $a_i,c_i$ are then
nonnegative with total sum at most $1/2$. Hence these coordinates
and a single filling coordinate in the chosen domain can replace
the entire last cube. All equations remain quadratic. Let $F$ be
the sum of the squared residuals after the affine substitutions,
including the equations for $r_i^2+h_i^2=1$.

For the strict test first use the intermediate last domain
$I^{2\ell}$ on $a_i,c_i$. The same reasoning gives equivalence
for $F=0$ on this larger box. Apply Lemma~\ref{lem:sample} to
the sentence with these last coordinates and matrix $F\le t$.
The earlier domains have fixed-degree descriptions with a fixed
number of blocks, as detailed below. Compactness still gives
equivalence at $0$ and $\delta=2^{-2^h}$. In particular $h$
is chosen before enlarging the last domain to include the chain.

Now use a single member of the chosen last family with
$2\ell+4h+2$ coordinates, comprising $a_i,c_i$, the chain of
\eqref{qq:chain} and one filling coordinate. Test $F+W_h<0$.
The exact chain has nonnegative entries of total sum at most
\[
 4\sum_{i=0}^h d_i\le
 \frac{4}{16}\frac{1}{1-1/16}<\frac12 ,
\]
since $d_{i+1}\le d_i/16$. Thus every exact solution can be
combined with the chain in this one domain. Conversely every
point in the new domain has all coordinates in $I$. Failure
of the relaxed sentence on the larger box forces $F>\delta$
against suitable universal choices, and
Lemma~\ref{qq:contract} precludes even a weak success. The
negated polynomial and dual prefix handle a final universal
block as in Theorem~\ref{qq:sparse}.

For completeness, the domains for odd $p$ may be described by
adjoining to a block coordinates $s_i\ge0$ with
$s_i^2=z_i^2$ and imposing the indicated test on $\sum s_i^p$.
Use the entire guard conjunctively for an existential block
and as antecedent for a universal block. This gives exactly
the prescribed domains because the nonnegative roots are
unique. The guard variables belong to the same quantifier
block as $z$, and no expansion into a disjunction over orthants
is needed. This proves membership and justifies the fixed-block
sampling step. All substitutions and expansions have polynomial
length since only fixed-degree expressions are expanded.
\end{proof}

The proof also applies to any families in $I^n$ with the
nonnegative completion property above and polynomial-size
bounded-degree guards of the same kind. The filling coordinate
need not be unique. In particular one may use the positive
part of any of the displayed balls or spheres. The role of the
nonnegative coordinates is confined to constructing preimages
and exact final witnesses. The estimate for an erroneous witness
must hold on the whole ambient box, which is why the chain bound
in Lemma~\ref{qq:contract} allowed both signs.

\section{Correlation matrices and the regularity of witnesses}
\label{sec:corr}

The previous reductions ask which compact sets can replace a
cube. A second question concerns the regularity of a choice of
preimages. In the following example an increase in permitted
rank eventually changes the best possible continuity estimate,
although the attainable values of every objective under
consideration have already stabilized at rank two.

For a positive integer $q$ put
\[
 \mathcal E_n(q)=\{X\in\R^{n\times n}: X=X^{\mathsf T},
 \ X\succeq0,\ X_{ii}=1,\ \operatorname{rank}X\le q\}.
\]
These are Gram matrices of $n$ unit vectors in $\R^q$. For
$q\ge n$ one obtains the elliptope, and for $q=1$ one obtains
the sign matrices $ss^{\mathsf T}$, $s_i\in\{-1,1\}$.
For the connection with the cut polytope see Laurent and Poljak
\cite{corrLP}. Rank bounds for positive semidefinite completions
of feasible partial matrices are studied via Gram dimension in
Laurent and Varvitsiotis \cite{corrLV}. Here we allow every
tuple in a full cube and ask for a single completion map on
that cube.

Let $G$ be a finite simple graph on $n$ vertices with $m$ edges.
Write $\pi_G(X)$ for the entries $X_{ij}$ indexed by its edges,
one per unordered pair. Use the maximum norm on lists and the
entrywise maximum norm on matrices. A section of $\pi_G$ means
a right inverse on $[-1,1]^m$. We call it $\alpha$-H\"older if
some finite $C$ bounds the distance between images by $C$ times
the $\alpha$th power of the distance between arguments.

\begin{theorem}\label{thm:corr}
Suppose $m\ge1$.
\begin{enumerate}
\item For any $q\ge2$ the projection of $\mathcal E_n(q)$ is
the entire cube if and only if $G$ is a forest.
\item For a forest there is a semialgebraic $1/2$-H\"older
section into $\mathcal E_n(2)$. There is a polynomial Lipschitz
section into $\mathcal E_n(m+1)$.
\item For a forest, any $\alpha$-H\"older section with
$\alpha>1/2$ must take a value of rank at least $m+1$.
This holds even for a section defined only in a relative
neighborhood of the all-ones corner.
\end{enumerate}
\end{theorem}

\begin{proof}
If $G$ has a cycle, assign $1$ to all but one edge of that
cycle and $-1$ to the remaining edge. Inner product $1$
forces equality of the two unit vectors. Following the path
forces the endpoints of the remaining edge to agree, a
contradiction in every dimension.

Root each component of a forest, including isolated vertices.
Give every root vector $(1,0)$. For each edge $e$ from parent
to child, multiply the parent's column by
\[
 R(x_e)=
 \begin{pmatrix}
 x_e&-\sqrt{1-x_e^2}\\
 \sqrt{1-x_e^2}&x_e
 \end{pmatrix}.
\]
This is an orthogonal matrix and the child's inner product
with its parent is $x_e$. The resulting Gram matrix is
semialgebraic. For $x,y\in[-1,1]$,
\[
 |\sqrt{1-x^2}-\sqrt{1-y^2}|
 \le\sqrt{|x^2-y^2|}\le\sqrt{2|x-y|}.
\]
Telescope each product of rotations along a path. The other
factors have operator norm one, so the vector difference is
bounded by a constant times the path length times
$\|x-y\|_\infty^{1/2}$. Taking inner products proves the first
regularity assertion.

For a different section give all roots the same unit vector
$b_0$, and reserve a fresh orthogonal unit vector $b_e$ for
each edge. From the parent vector $w$ set the child equal to
\[
 x_e w+\sqrt{1-x_e^2}\,b_e .
\]
In an order with every parent first, $b_e$ is perpendicular
to all previous vectors. The inner product of two vertices is
the product of the edge labels on the two paths from their
last common ancestor to the vertices. For different components
identify all roots before taking these paths. This formula
follows by stripping the most recently added endpoint, whose
fresh direction contributes zero to the inner product. Thus
the Gram entries themselves are polynomials, including at the
boundary. Telescoping products of factors in $[-1,1]$ gives
Lipschitz constant at most $m$. The $m+1$ vectors $b_0,b_e$
bound the rank.

For necessity, write $S$ for any section satisfying the
stated H\"older condition. At a point with $x_e=1-\delta_e$
choose unit vectors $w_i$ with Gram matrix $S(x)$. The choice
may be made independently at each point. Put $D_e=w_i-w_j$
for the two endpoints in a fixed order. We have
$\|D_e\|^2=2\delta_e$. Compare $S(x)$ to its value with only
coordinate $e$ changed to one. At the latter point the two
rows agree, so for every vertex $l$,
\[
 |\langle D_e,w_l\rangle|\le2C\delta_e^\alpha .
\]
For two different edges this implies, by interchanging them,
\[
 |\langle D_e,D_f\rangle|
 \le4C\min(\delta_e^\alpha,\delta_f^\alpha).
\]
These estimates use only entries of Gram matrices. No
continuous choice of the vectors has been assumed.

Choose positive integers $a_1<\cdots<a_m$ with
$(2\alpha-1)a_{i+1}>a_i$. Set $\delta_i=t^{a_i}$ and let
$t$ decrease to zero. Normalize each $D_i$ by its length.
The inner product of the normalized vectors for $i<j$ is
bounded in modulus by
\[
 2C t^{(\alpha-1/2)a_j-a_i/2},
\]
which tends to zero. Their inner products with any one fixed
vertex vector $w_l$ also tend to zero, since $\alpha>1/2$.
The Gram matrix of the $m$ normalized differences and $w_l$
therefore tends to the identity of order $m+1$. Its determinant
is nonzero for all sufficiently small positive $t$. These
vectors belong to the span of the $w_i$, proving the rank
bound. All points compared lie in any prescribed relative
neighborhood of the corner once $t$ is small enough.
\end{proof}

\begin{example}
On the path with two edges, prescribe $X_{12}=x$ and
$X_{23}=y$. In rank at most two the determinant condition gives
\[
 (X_{13}-xy)^2=(1-x^2)(1-y^2).
\]
With $y=0$, the absolute value of $X_{13}$ already obstructs
a Lipschitz selection at $x=1$. The rank-three completion
$X_{13}=xy$ is polynomial. The separated rates of approach in
Theorem~\ref{thm:corr} allow this obstruction to be detected
at the corner itself and simultaneously in many directions.
\end{example}

\subsection{Testing a polynomial on a sequence of matrices}

Fix the alternating prefix $\mathcal P$. Replace each block of
scalar choices by a matrix from $\mathcal E_n(q)$, where $n$
may depend on the block. The input explicitly specifies the
dimensions, with polynomially many matrix entries. A test may
inspect the entries on a designated path in each block. In
particular there are no products of matrices implicit in the
encoding of a polynomial.

\begin{corollary}\label{cor:corr}
For every fixed $q\ge2$, and also for unrestricted correlation
matrices, truth of a single strict or weak quartic inequality
on these blocks is $\mathcal P\R$-complete. Hardness holds with
the sparse bounds of Theorem~\ref{qq:sparse} on the polynomial
in the observed entries. For a final existential block the
sum-of-squares equation version is complete as well. If all
blocks have rank at most one, the strict and weak quartic
problems are instead complete for $\mathcal B(\mathcal P)$.
\end{corollary}

\begin{proof}
For the upper bound quantify $n$ vectors of length $\min(n,q)$
in the block, of length $n$ in the unrestricted case. Impose
unit lengths with the appropriate conjunction or implication
and substitute inner products for entries. Every legal matrix
has a presentation and all presentations have the same effect
on the test. The polynomial expansion has polynomial size since
the degree is bounded. For hardness use a path of $m$ edges
for $m$ old scalar choices and replace each variable by its
corresponding entry. By Theorem~\ref{thm:corr} every legal
block maps into the old cube and every old block has a
preimage. Induction from the last quantifier back gives truth
equivalence. In fact the attainable sets at a single move
are identical, so the iterated extrema of every continuous
payoff on the observed coordinates are identical. The
interaction graph refers to that payoff, with the Gram
conditions part of the domain.

In rank one the path coordinates are independent signs.
Given them, start the first vertex at $1$ and multiply by the
successive signs. Conversely every legal matrix arises from
a sign vector. This proves Boolean membership, since evaluating
an explicit rational quartic on signs takes polynomial time.
For hardness use the quantified circuit characterization
of the Boolean levels \cite{qqStock,qqWrath}. For a final
existential block include the gate values there. Convert each
sign $s$ to a bit $(1+s)/2$, impose $c=ab$ for AND and
$c=1-a$ for NOT, and require the output bit one. Let $F$ be
the sum of the squares of these residuals in bit coordinates.
On signs $F$ is an integer, zero exactly for an accepting
consistent evaluation. Test $2F-1<0$ or $2F-1\le0$ and clear
denominators. For a final universal block apply the construction
to the dual prefix and complemented circuit and negate the
test, using that $2F-1$ never vanishes. This proves both bounds.
\end{proof}

There are two distinct rank thresholds here. Rank two realizes
all cube plays on a path. A Lipschitz realization of the
entire path cube requires rank equal to the number of vertices.
The complexity classifications do not require a separation
between the Boolean and real hierarchies.

\begin{corollary}[An exact witness with limited regularity]
Let $G$ be a forest with $m\ge2$. Take $2\le q\le m$. In
the sentence
\[
 \forall x\in[-1,1]^m\quad
 \exists X\in\mathcal E_n(q)\qquad
 \sum_{ij\in E(G)}(X_{ij}-x_{ij})^2=0
\]
there is a semialgebraic $1/2$-H\"older strategy, and there is
no strategy of any larger H\"older exponent. Even when both
players use only real vectors, the same conclusion holds if
the second move specifies $n$ unit vectors in $\R^q$ and
$X_{ij}$ is replaced by their inner product. In that version
the payoff has degree four.
\end{corollary}
\begin{proof}
For matrices this is exactly the section problem. For vectors
the rotation construction gives the required witnesses, padded
with zeros. If a more regular strategy existed, taking its
Gram matrix would preserve the exponent because inner products
are Lipschitz on bounded pairs of vectors. This would contradict
Theorem~\ref{thm:corr}.
\end{proof}

The distinction persists for approximation in a simple form.
For any tolerance $\tau>0$, first clip each input coordinate
to $[-1+\eta,1-\eta]$ with
$0<\eta\le\min(1/2,\sqrt{\tau/m})$. The rotation construction
on this smaller cube is Lipschitz, since the derivative of its
square root term is bounded by $1/\sqrt{\eta}$. The resulting
strategy on the entire cube has squared residual at most
$m\eta^2\le\tau$. The Lipschitz constants of such strategies
must become unbounded as $\tau$ tends to zero when $q\le m$.
Otherwise take a sequence with a common bound, extract a
convergent subsequence on a countable dense set by compactness,
and extend the convergence uniformly using finite nets and
the common bound. The limit would be a Lipschitz section.
Thus the obstruction to exact regular witnesses can remain
invisible to every fixed positive tolerance.
\section{Matching semialgebraic sets by Euclidean motions}
\label{sec:geo-matching}

Jungeblut, Kleist and Miltzow~\cite{JKM} classified the ordinary
Hausdorff threshold problem using a universal--existential class with
strict comparisons. Its relation to the unrestricted second level is
explained in~\cite{SS,SCM}. We allow one motion to be chosen before
testing the distance. This addresses the translation question in
\cite[A43]{SCM} and the ambient-isometry problem in
\cite[A-Open6]{SCM}. The latter compares subsets of the \emph{same}
Euclidean space. We make no assertion about intrinsic
Gromov--Hausdorff distance.

Write $\|\,\cdot\,\|$ for the Euclidean norm. For nonempty sets put
\[
 d_H(A,B)=\max\left\{
 \sup_{a\in A}\inf_{b\in B}\|a-b\|,\,
 \sup_{b\in B}\inf_{a\in A}\|a-b\|\right\}.
\]
Allow infinite distance, take the distance between two empty sets
to be zero and assign distance $+\infty$ if exactly one is empty.
Inputs are quantifier-free semialgebraic descriptions
with rational data, in variable ambient dimension, and a rational
threshold $d$.

\begin{theorem}\label{thm:matching}
Let $\mathcal G$ be the translations, the orientation-preserving
Euclidean motions, or all Euclidean motions. For either comparison
$\triangleleft\ \in\{\le,<\}$, both problems
\[
 \exists g\in\mathcal G\quad d_H(gA,B)\triangleleft d,
 \qquad
 \inf_{g\in\mathcal G}d_H(gA,B)\triangleleft d
\]
are $\Sigma_3\R$-complete. Hardness holds at $d=1$ for nonempty
compact real algebraic sets, each described by a finite union of
common zero sets of integer polynomials of degree at most two.
\end{theorem}

Choosing motions on both inputs gives the same tests, by applying
the inverse of the second motion to both sides. The representation
in the theorem allows a disjunction of systems of quadratic equations.
Converting this to one polynomial by multiplying sums of squares
can raise its degree.

\subsection{Upper bounds without compactness}

Every motion has the form $g(a)=Oa+t$ with $O^\mathsf{T}O=I$.
Indeed, after subtracting the image of the origin, polarization
recovers all inner products with the images of the standard basis,
which form an orthonormal basis. Translations impose $O=I$ and
orientation-preserving motions impose $\det O=1$. The last test
has polynomial-size arithmetic equations. For example form the
first $n$ powers of an $n$-by-$n$ matrix and use Newton's identities
\[
 e_0=1,\qquad
 j e_j=\sum_{i=1}^j(-1)^{i-1} e_{j-i}\operatorname{tr}(O^i),
 \qquad \det O=e_n .
\]
All motion variables and their auxiliary values can be guessed
in the first block.

For $d\ge0$ impose, for each $a\in A$ and $\epsilon>0$, the
existence of $b'\in B$ with $\|g(a)-b'\|^2\le(d+\epsilon)^2$.
Impose also the reverse test for $b\in B$, with a fresh $a'\in A$.
The universal choices can be made together, followed by the two
existential choices, using implications to guard membership and
positivity. The $\epsilon$ test handles nonattained pointwise
infima. Negative weak thresholds fail. Strict comparison amounts
to guessing a nonnegative $d'<d$ in the first block and using
the weak test at $d'$. For strict comparison the existence and
infimum versions agree.

For the weak infimum test define $M(u)$ to mean that some motion
attains distance at most $d+u$. The infimum is at most $d$ exactly
when $M(u)$ holds for all sufficiently small $u>0$. Now $u$ is
the only free variable. Lemma~\ref{lem:sample} allows a single
evaluation at the end of a polynomial-length squaring chain.
Include this chain in the leading existential block. Polynomial
expressions given by circuits can throughout be evaluated by
equations in the last existential block, including those used
in guards, by requiring all gate identities unconditionally.
This proves membership in all cases.

\subsection{The configurations}

By Theorem~\ref{thm:main} we may start with
\begin{equation}\label{eq:geo-source}
 \exists x\in I^p\quad \forall y\in I^q\quad \exists z\in I^r
 \quad \bigwedge_{\nu} F_\nu(x,y,z)=0 ,
\end{equation}
where the $F_\nu$ have degree at most two. These are the
individual residuals before summing squares.
Replace each interval by the unit circle and read the first
coordinate. Its projection onto $I$ is surjective, so this
preserves the sentence. Put $T_j=(S^1)^j$ and continue to write
$x,y,z$ for the lifted variables and $F_\nu$ for the pullbacks.
By padding unused coordinates assume
$p,q,r\ge1$ and $\ell=2q+2r+1>2p$.

The space of dimension $D=2p+\ell$ is the orthogonal
sum $X\oplus Q$ with $X=\R^{2p}$ and
$Q=\R^{2q}\oplus\R^{2r}\oplus\R$. Set
\[
 N=100(p+q+r),\qquad \eta=\frac{2N}{N^2+r},
 \qquad h=\frac{N^2-r}{N^2+r}.
\]
Thus $h^2+r\eta^2=1$, $9/10<h<1$, and each of
$\eta\sqrt p,\eta\sqrt q,\eta\sqrt r$ is less than $1/10$.
The main parts of the sets are
\begin{align*}
 S={}&\{(0,\eta y,0,3/2):y\in T_q\},\\
 A_{\rm main}={}&
 \{(0,\eta y,0,0):y\in T_q\}\ \cup\ S,\\
 B_{\rm main}={}&
 \{(\eta x,\eta y,\eta z,h):
       x\in T_p,\ y\in T_q,\ z\in T_r,\ F_\nu(x,y,z)=0\ \forall\nu\}
       \ \cup\ S .
\end{align*}
Call the points at last coordinate zero challenges and those at $h$
witnesses. Each constraint is tested directly on the displayed
coordinates, dividing the scaled blocks by $\eta$. No projection
is needed to specify $B_{\rm main}$.

Let $e_1,\ldots,e_\ell$ be the standard basis of $Q$ and put
\[
 c_0=100e_1,\qquad c_j=c_0+1000j e_j\quad(1\le j\le\ell).
\]
At each of these centers $c$ append to $A$ and $B$, respectively,
\begin{equation}\label{eq:geo-marks}
 A_c=c+\{v\in X:\|v\|^2=p\eta^2\},
 \qquad
 B_c=\{c\}\cup\bigl(c+\{u\in Q:\|u\|^2=1\}\bigr).
\end{equation}
Take unions of all the indicated parts. This uses polynomially
many equations and bits, including after clearing denominators.
The use of circles makes the norm of each intended translation
constant, so a sphere in~\eqref{eq:geo-marks} suffices in place
of a solid ball. Both inputs are closed, bounded and nonempty.

\subsection{What the motions recover}

\begin{lemma}\label{lem:geo-marks}
If~\eqref{eq:geo-source} is true, a translation achieves distance
one. Conversely, even after embedding both configurations by adding
any number of zero coordinates, every Euclidean motion achieving
distance at most one yields a winning $x$ in~\eqref{eq:geo-source}.
Every such motion has distance exactly one.
\end{lemma}

\begin{proof}
Given a winning $x_*\in T_p$, translate by $t=\eta x_*\in X$.
Each translated $A_c$ contains $c$, so it covers $B_c$ within
one. Its own points have distance at most $2\eta\sqrt p<1$
from $c$. The two copies of $S$ cover one another within
$\|t\|$. Each witness is within one of the translated point of
$S$ with the same $y$, since the squared distance is at most
\[
 (2/10)^2+(1/10)^2+(6/10)^2<1.
\]
For a challenge with coordinate $y$, choose a witness using
$x_*,y$. The squared distance is $h^2+r\eta^2=1$.

Conversely let $g(a)=Oa+t$ be a successful motion in the possibly
larger space. Each part lies in the radius-two ball about its
center, taking zero as center of the main part. A matched pair of
points at distance at most one gives corresponding centers after
motion at distance at most five. Because the centers within either
configuration are separated by at least $100$, and coverage holds
in both directions with minima attained by compactness, this
correspondence is a bijection. Pairwise distances of corresponding
centers differ by at most ten. The unique closest pair $\{0,c_0\}$
must map to itself, since all other pair distances are at least
$1000$. Each $c_j$ for $j\ge1$ has minimum distance $1000j$ to
that pair, fixing its label. The distances of $0$ and $c_0$ to
$c_1$ differ by $100$, so their labels also agree.

Write $U=OX$ and let $P$ project orthogonally onto $U^\perp$.
As $\ell>\dim U$, take a unit vector $u\in Q\cap U^\perp$.
For every auxiliary center $c$, the two points $c\pm u$ must lie
within one of $g(A_c)$, which is contained in $g(c)+U$. Hence
\[
 \|P(c-g(c))+u\|^2\le1,\qquad
 \|P(c-g(c))-u\|^2\le1 .
\]
Adding gives $P(c-g(c))=0$. Subtracting the equations for $c_j$
and $c_0$ gives $Pe_j=Oe_j$ because $Oe_j\perp U$. Its norm is
one, so $Pe_j=e_j=Oe_j$. Consequently $O$ fixes $Q$ pointwise
and $t\in U\subseteq Q^\perp$. In additional dimensions we do
not need $U=X$.

A transformed challenge is now $t+(0,\eta y,0,0)$. Its last
$Q$ coordinate rules out coverage by $S$. Its squared distance
to a witness with parameters $x',y',z'$ is precisely
\[
 1+\|t-\eta x'\|^2+\eta^2\|y-y'\|^2,
\]
regarding $x'$ as a vector in the original $X$. Each challenge
therefore has a witness with $y'=y$ and $x'=t/\eta$. This
forces $t$ back into $X$ and recovers a single winning choice
for every $y$. All challenges have distance exactly one.
\end{proof}

For nonempty compact inputs the infimum of the distances is
attained for each of the three groups. On a minimizing sequence
the orthogonal parts lie in a compact set, and the images of any
one source point stay bounded, so the translations stay bounded
as well. Take a convergent subsequence and use uniform convergence
on the source and the triangle inequality for $d_H$. This proves
the weak-comparison assertions of Theorem~\ref{thm:matching}.

\subsection{Strict comparison at the same threshold}

A small contraction makes the positive instances strict. The
required contraction may have a denominator with exponentially
many bits. We use extra coordinates to specify it and must
control the extra motions thereby introduced.

Consider the original configurations in dimension $2D+1$,
padded by zeros. Let $L(u)$ assert that some unrestricted motion
attains distance at most $1+u$. On a negative instance this is
false for all sufficiently small positive $u$ by attainment and
Lemma~\ref{lem:geo-marks}. Apply Lemma~\ref{lem:sample} to
$L(u)$ and obtain $\delta=2^{-2^a}$ by a chain of length $a$.
The syntax of $L$ is independent of that length. On each negative
instance $L(\delta)$ is false.

This test controls \emph{all} larger embeddings as well. For any
motion, the original $D$-space containing $B$, the orthogonal
image of the original $D$-space containing $A$, and the translation
vector span a space of dimension at most $2D+1$. Isometrically
place this span in $\R^{2D+1}$ while fixing the original space.
The induced isometric linear map on the source $D$-space extends
to an orthogonal matrix by completing orthonormal bases. This
reproduces every cross-distance in the test dimension.

Append to both sets the same fixed coordinates
\[
 b_0=1/2,\qquad b_{i+1}=b_i^2\quad(0\le i<a),
\]
and multiply all original coordinates by $s=1-b_a/2$.
For an original constraint $P(v)=0$ of degree at most two,
use its degree-two homogenization $s^2 P(v/s)=0$ in the new
coordinates. As $s>0$, this implements the scaled configurations
exactly with quadratic equations and polynomial bit length.
The fixed extra coordinates can be removed by a common translation
for the distance analysis. A positive instance now has a translation
achieving $s<1$. If a negative instance admitted any motion of
distance at most one, undoing the scaling would yield distance
at most
\[
 \frac{1}{1-\delta/2}\le 1+\delta .
\]
The span argument contradicts failure of $L(\delta)$. Thus the
new instances have optimum strictly below one even for translations
in the positive case and strictly above one even for unrestricted
motions in the negative case. This proves Theorem~\ref{thm:matching}.

\section{Shattering with real parameters}
\label{sec:geo-shatter}

Given a quantifier-free formula $\phi(u,v)$ with rational data,
write $\mathcal F=\{F_v:v\in\R^m\}$ where
$F_v=\{u\in\R^n:\phi(u,v)\}$. A finite set $P$ is
\emph{shattered} if the traces $P\cap F_v$ exhaust its power
set. The VC dimension is the supremum of the sizes of shattered
sets. The universal choice in this problem asks for a pattern on
a finite sample. The following characterization of
\cite[A-Open5]{SCM} keeps that choice discrete.

\begin{theorem}\label{thm:shattering}
Testing whether the VC dimension is at least a given integer
is polynomial-time many-one equivalent to truth of sentences
\begin{equation}\label{eq:geo-mixed}
 \exists x\in\R^p\quad \forall b\in\{0,1\}^k\quad
 \exists z\in\R^r\quad \psi(x,b,z)
\end{equation}
with a quantifier-free semialgebraic matrix. From such a sentence
one can produce a family defined by a single nonnegative integer
polynomial equation of degree at most four in points and parameters
together. Each member contains at most $k+1$ points, all on a fixed
sphere. The VC dimension is $k+1$ for a true sentence and $k$ otherwise.
\end{theorem}

\begin{proof}
For the upper reduction we must control a binary threshold. If the
description has $s$ polynomial tests of degrees at most $D$, the
Goldberg--Jerrum bound~\cite[Theorem~2.2]{GJ} gives VC dimension
at most $2m\log_2(8eDs)$, enlarging $m,s,D$ to at least one.
An upper bound on the logarithm is five plus the sum of the bit
lengths of $s,D$. This is polynomial even for binary powers, or
for circuits by bounding degree growth by a factor of two per
multiplication gate. Accept a nonpositive threshold and reject
a threshold above this polynomial upper bound. For a remaining
threshold $k$, guess $k$ distinct points, universally choose $k$
bits and guess one parameter whose membership tests at the
points match the bits. The number of copies of the description
is polynomial. Gate equations, if needed, can be imposed in the
final existential block.

For the converse we adapt the use of labels in Boolean
shattering reductions, cf.~\cite{SchaeferVC}. To keep the sample
bounded use the injective map
\[
 \iota(x)=\frac{(2x,\,\|x\|^2-1)}{1+\|x\|^2}\in S^p .
\]
Indeed the first $p$ coordinates divided by one minus the last
recover $x$. Write $e_0,\dots,e_k$ for the coordinate vectors
of $\R^{k+1}$. The parameters include $x,z$ and a mask
$(b_0,b_1,\dots,b_k)$. For a valid bit mask satisfying
\[
 b_0=0\quad\text{or}\quad\psi(x,(b_1,\dots,b_k),z)
\]
the desired member consists of precisely the points
$(\iota(x),e_i)$ for which $b_i=1$. Every invalid choice gives the
empty set. All displayed points have norm $\sqrt{2}$.

For any fixed $x$ the labels $1,\dots,k$ can be shattered by
setting $b_0=0$. A winning $x$ allows every pattern on the full
$k+1$ labels. Conversely a shattered sample of size $k+1$ is
contained in a member realizing the full pattern. It must therefore
exhaust the labels at a single $x$. Each pattern containing label
zero forces that same $x$ by injectivity, forces the entire mask
by the size and form of the sample, and supplies a valid $z$.
Label zero thus enforces a witness even when all original bits
are zero.

We detail the implementation because an existential projection
in the point coordinates could change the representation. Use
extra \emph{parameters} to evaluate the mask test and formula by
quadratic equations. Compute arithmetic gates explicitly. For a
tested value $f$, introduce three bits of sum one for negative,
zero and positive. Require $hf=0$ for the zero bit $h$ and
$a(fv^2-1)=0$ for the positive bit $a$ with fresh $v$, splitting
products by gates. Use the same test with $-f$ for the negative
bit. Products and complements evaluate Boolean gates, and the
output guard must be one. Verify the numerator and positive
denominator of $\iota(x)$ with further gates. For a point
$(u,\lambda)$ require the denominator times $u$ to equal the
numerator and impose
\[
 \lambda_i^2=\lambda_i,\qquad
 \sum_{i=0}^k\lambda_i=1,\qquad \sum_{i=0}^k\lambda_i b_i=1 .
\]
The parameter equations can be satisfied for every valid choice
independently of $u,\lambda$, and any violation gives an empty
member. Clear rational denominators in each equation and sum
the squares of the residuals. The expanded quartic has polynomial
bit size and gives exactly the required shattering behavior.
\end{proof}

Restricting a universal real block by a bit guard puts
\eqref{eq:geo-mixed} in $\Sigma_3\R$. Whether arbitrary real
universal choices at this level reduce to Boolean ones remains
a separate question.

\section{Isolated points on compact quartic zero sets}\label{sec:basiclocal}
\label{sec:geo-isolated}

For a specified point the isolation test has a universal-level
classification. B\"urgisser and Cucker~\cite[Corollaries 6.7, 6.8
and 9.4]{BCgeo} also give a reduction from specified isolation to
existence of an isolated point. To capture the existential choice
in \cite[A-Open3]{SCM}, we construct a finite algebraic set of
candidates for that choice without enumerating them.

\begin{theorem}\label{thm:isolated}
Given a quantifier-free semialgebraic set with rational data,
deciding whether it has an isolated point is $\Sigma_2\R$-complete.
Hardness holds for a nonempty compact real zero set of a single
nonnegative integer polynomial of degree at most four.
\end{theorem}

Membership follows by guessing a point of the set and a positive
radius, then universally excluding other points of the set from
that ball. For hardness take the complement of the closed-cube
$\forall\exists$ equation problem. Only the known second level
of the normal form is needed here, cf.~\cite[Propositions 2.14
and 2.18]{SS}. The question is
\[
 \exists x\in I^n\quad\forall y\in I^m\quad G(x,y)\ne0,
\]
with $G$ an integer polynomial of degree at most four. Take
$n,m\ge1$ by padding. Lift to $X=T_n$, $Y=T_m$ using the
circle projection as above. Keep the letter $G$ for the lifted
polynomial and put
\[
 F=G^2,\qquad V=\max_{x\in X}\min_{y\in Y}F(x,y).
\]
All extrema here exist. Indeed the minimum over the fixed compact
$Y$ varies continuously by uniform continuity on $X\times Y$.
The sentence is true exactly when $V>0$. Call such an $x$ with
strictly positive minimum winning.

\subsection{Candidate systems for a perturbed minimum}

For a polynomial $H$ let $D_x H$ and $D_y H$ denote its lists
of derivatives along the circle directions, using
$-b\partial_a+a\partial_b$ at each pair $(a,b)$. For
$1\le k\le n+1$, consider $x\in X$, pairwise distinct
$y_1,\dots,y_k\in Y$, and $\lambda\in\R^k$ with
$\sum_i\lambda_i=1$. Impose
\begin{equation}\label{eq:geo-candidate}
 \begin{aligned}
 D_y H(x,y_i)&=0 &&(1\le i\le k),\\
 H(x,y_i)-H(x,y_1)&=0 &&(2\le i\le k),\\
 \sum_{i=1}^k\lambda_i D_x H(x,y_i)&=0 .
 \end{aligned}
\end{equation}

\begin{lemma}\label{lem:geo-critical}
Every maximizer of $\min_{y\in Y}H(x,y)$ occurs in one of
the systems~\eqref{eq:geo-candidate}.
\end{lemma}
\begin{proof}
Fix such a maximizer $x$. The set of $x$-gradients at its
minimizing replies is compact. If zero lay outside its convex
hull, strict separation would give a direction of rotation with
uniformly positive derivative at those replies. By compactness
the derivative stays uniformly positive on a neighborhood of
the minimizing replies for a common short time. On the compact
complement, if nonempty, all values exceed the old minimum by
a positive common amount which persists for sufficiently short
rotations. A small positive rotation therefore raises the
minimum, a contradiction. By Carath\'eodory's theorem
\cite[Theorem~17.1]{RockGeo} at most $n+1$ distinct minimizing
replies suffice to represent zero. They have equal values and
vanishing derivatives along $Y$. This proves the lemma even
though the candidate equations allow weights of either sign.
\end{proof}

\begin{lemma}\label{lem:geo-pert}
There is a polynomial-time construction of integer polynomial
circuits $P_1,\dots,P_N$ such that for
$H_c=F+\sum_{j=1}^N c_jP_j$, every system
\eqref{eq:geo-candidate} has a finite solution set for almost
every $c\in\R^N$.
\end{lemma}
\begin{proof}
Use the linear forms $L_s$ on the $2m$ ambient $y$ coordinates
with coefficient vectors $(1,s,\dots,s^{2m-1})$ for integers
\[
 0\le s\le(2m-1)\binom{n+1}{2}.
\]
At any tuple of distinct $y_i$, some $L_s$ separates them, as
each pair excludes at most $2m-1$ values. Include among the
$P_j$ every $L_s^a$ for $0\le a\le2n+1$, and its products
with each single ambient coordinate of $x$ or $y$. The number,
degrees and circuit sizes are polynomial, as are the bit lengths
of the linear coefficients.

At the separated nodes $t_i=L_s(y_i)$ put
\[
 f_i(t)=\prod_{j\ne i}\frac{t-t_j}{t_i-t_j},\qquad
 h_i(t)=(1-2f_i'(t_i)(t-t_i))f_i(t)^2 .
\]
These interpolation polynomials of degree at most $2k-1$ have
$h_i(t_j)=\delta_{ij}$ and $h_i'(t_j)=0$. Multiplying $h_i(L_s)$
by arbitrary affine functions thus prescribes independent values
and first derivatives at the $k$ points $(x,y_i)$, including
after restriction to the circle directions. The interpolating
coefficients are used only to prove surjectivity.

The domain of $(x,y_1,\dots,y_k,\lambda)$ before the displayed
equations is a smooth manifold of dimension $n+km+k-1$, exactly
the number of scalar residuals. The derivative of the residuals
in the coefficient variables is surjective everywhere. Values
supply all differences, $y$-derivatives supply the first group,
and some nonzero weight allows arbitrary variation of the last
group through its $x$-derivatives. The joint zero set, including
coefficients, is a smooth manifold of dimension $N$. Sard's
theorem~\cite{SardGeo} applied to projection onto $\R^N$ gives
zero-dimensional or empty fibers off a null set. A discrete
semialgebraic set is finite by cell decomposition~\cite{BPR}.
This requires no compactness of the distinct-point domain or
weight space. A finite union of exceptional null sets handles
all $k$.
\end{proof}

\subsection{A deterministic choice using only polynomially many gates}

Allowing $c$ to vary among generic choices could introduce curves
through the intended isolated points. We fix $c$ by equations with
a unique solution. For each $k$, let $B_k(c)$ assert infinitude
of its candidate set. It has a polynomial-size fixed-block test.
Indeed, a semialgebraic set is infinite exactly when some point
of the set is nonisolated. One direction follows from the finite
cell decomposition and the converse is immediate. Guess a solution
tuple, quantify a positive radius universally, and require another
solution within that radius. All domain conditions, including
distinctness, are semialgebraic. Formal differentiation of the
circuits uses the sum and product rules gate by gate, with sharing.
All evaluation equations can go in the final existential block.

With $c$ free choose a power of two $D$ strictly above the
eliminated degree bounds of Lemma~\ref{lem:bounds} for all $B_k$.
Put
\[
 c_j(t)=t^{D^{j-1}},\qquad 0<t<1 .
\]
Distinct monomials in any nonzero eliminated polynomial map to
distinct powers of $t$ by base-$D$ expansion. Such a polynomial
is nonzero along the curve for all sufficiently small positive
$t$. Consequently at each sufficiently small specialization the
signs of all these polynomials are locally constant in the
\emph{full} coefficient space, with identically zero polynomials
causing no restriction. If $B_k$ held there it would hold on
an open set, contrary to Lemma~\ref{lem:geo-pert}. Thus all the
candidate sets are finite eventually along this curve.

Write $E_t=\sum_j c_j(t)P_j$ and
$M_t=\max_{X\times Y}|E_t|$. We need also
\[
 V=0\quad\text{or}\quad 3M_t<V .
\]
This holds eventually by uniform convergence. Its first alternative
is $\forall x\in X\ \exists y\in Y\ F(x,y)=0$. The second is
\[
 \exists x\in X\quad\forall (y,v,w)\in Y\times X\times Y
 \quad F(x,y)>3|E_t(v,w)|,
\]
by attainment. These tests have a fixed number of blocks.
After substituting the power chain into the $B_k$ and the last
tests, apply Lemma~\ref{lem:sample} with $t$ the only free variable.
Take the greatest of the required chain lengths $a$ and set
$t=2^{-2^a}$. The bounds come from syntax alone. Both $a$ and
$N\log_2 D$ are polynomially bounded, so the fixed perturbation
uses polynomially many squaring gates, without writing its full
denominators.

Set $H=F+E_t$ at this specialization. If $V>0$, any maximizer
$x_*$ of the perturbed minimum satisfies
\[
 \min_y F(x_*,y)\ \ge\ \min_y H(x_*,y)-M_t
 \ \ge\ V-2M_t>0 .
\]
The finite candidate systems therefore contain at least one
winning $x$ in the positive case. They contain a candidate in
either case by Lemma~\ref{lem:geo-critical}.

\subsection{Attaching circles and reducing degree}

Implement distinctness by equations
$u_{ij}\|y_i-y_j\|^2=1$ with unique auxiliary values. Take the
disjoint union of the candidate systems with an extra coordinate
equal to the branch index $k$ and with unused coordinates fixed
to zero. A product over branches of sums of squares of branch
residuals specifies this finite nonempty set $C$ by a polynomial-size
circuit. Neither the cardinality of $C$ nor a bound on its
coordinates is needed.

Over each candidate introduce $\rho,s\in\R$ and $m$ pairs
$w_i\in\R^2$. Require
\[
 \rho^2+s^2=1,\qquad \|w_i\|^2=s^2\ (1\le i\le m),
 \qquad \widehat G(x,w,s)=0,
\]
where $\widehat G$ is the termwise homogenization $s^4G(x,w/s)$
in the second argument to degree four. At $s=0$ there are precisely
two poles, with $w=0$ and $\rho=\pm1$. For $s\ne0$ all solutions
come from counterexamples $y=w/s\in Y$ with $G(x,y)=0$. Each
counterexample gives the whole circle
\[
 (\rho,s,w)=(\cos\theta,\sin\theta,y\sin\theta).
\]
A losing candidate has a union of such circles containing both
poles and no isolated point. A winning candidate has just the
two poles. Since $C$ is finite, different candidates cannot
destroy isolation, even when they have the same $x$ coordinate.
The total set is nonempty and compact, being closed with base
$C$ finite and all added coordinates bounded by one.

Finally impose every arithmetic gate by its own equation of degree
at most two, including constant chains and gates of inactive
branches. The graph of these evaluations is homeomorphic to
the original set by continuous evaluation and projection. In
particular it stays compact and preserves isolation. Clearing
denominators separately in these small equations and summing
squares gives a single nonnegative integer polynomial of degree
at most four and polynomial expanded bit length. This proves
Theorem~\ref{thm:isolated}.

\begin{corollary}
Testing for at least $m$ isolated points, where $m$ is a positive
integer given in unary, is $\Sigma_2\R$-complete under the same
compactness and degree restrictions. Hardness holds for every
fixed $m\ge1$.
\end{corollary}
\begin{proof}
Guess $m$ distinct points and radii in the first block and test
all isolation conditions with one universal point. For hardness
adjoin $\lceil\log_2 m\rceil$ independent bit coordinates with
equations $b^2=b$, adding their squared residuals to the output
polynomial. This makes disjoint copies, so one isolated point
suffices to produce at least $m$, and absence is preserved.
\end{proof}

\section{One-sided matching, rotations and changes of scale}
\label{gg:motions}

We return to the distance problem of Section~\ref{sec:geo-matching}.
Two changes to the quantifiers lead to different geometric issues.
If one direction of coverage is removed, all the constraints must be
enforced by points of the moving set. If the moving set can also be
rescaled, a small copy may fit near a single point of the target.
We first separate these effects. This will let us change the topology
and the algebraic descriptions of the inputs in later sections.

For nonempty bounded sets put
\[
 h(A,B)=\sup_{a\in A}\inf_{b\in B}\|a-b\|.
\]
Thus $h(A,B)\le d$ for compact inputs and $d\ge0$ means
$A\subseteq B+\overline B(0,d)$, where the bar denotes a closed
ball. We call this the directed comparison. The symmetric comparison
uses $d_H(A,B)=\max\{h(A,B),h(B,A)\}$. We distinguish matching under
translations, under linear orthogonal maps, under rigid motions and
under similarities. A similarity has the form
$g(v)=\lambda Ov+t$ with $\lambda>0$ and $O$ orthogonal. The
orientation-preserving restriction imposes $\det O=1$. Only the
first argument is moved. Allowing both sets to shrink independently
would change the question.

Matching finite point sets has a substantial algorithmic literature,
including the Voronoi analysis of Huttenlocher, Kedem and
Sharir~\cite{gg:HKS} and the fine-grained lower bounds of Bringmann
and Nusser~\cite{gg:BN}. Here the dimension is part of the input
and a short formula can specify a continuum of points. The directed
distance for such sets without optimization over motions is studied
in~\cite{JKM}. The additional outer choice is the source of the
third block below.

\begin{theorem}\label{gg:groups}
For nonempty compact semialgebraic inputs, the following threshold
problems are $\Sigma_3\R$-complete.
\begin{enumerate}
\item Directed or symmetric matching under translations, orthogonal
linear maps or rigid motions.
\item Symmetric matching under similarities.
\end{enumerate}
For groups involving orthogonal matrices one may require positive
determinant. In each case one may ask whether a transformation
exists, or compare the infimum, and use either $<$ or $\le$.
Hardness holds at threshold one, with strict separation of the
two cases, on finite unions of sets given by systems of quadratic
equations. All statements about restricted inputs are on the
indicated promise.
\end{theorem}

For the upper bounds, omit the second direction in the formula of
Section~\ref{sec:geo-matching} when appropriate. Set $t=0$ for
orthogonal linear maps and introduce $\lambda>0$ in the initial
block for similarities. The same one-variable sampling for the weak
infimum comparison applies. In particular this upper bound does not
need attainment at a positive scale. For comparison, the directed
infimum with unrestricted similarities is always zero on these
inputs. Choose a target point as translation and let the scale tend
to zero. The directed test with strict positive threshold is then
automatic, while exact inclusion at zero can still be a separate
problem.

\subsection{A directed construction for translations}

Use the circle coordinates, constants, and orthogonal splitting
$X\oplus Q$ of Section~\ref{sec:geo-matching}. In this section write
$h_0$ for the old height $h$, to distinguish it from the directed
distance. Set $a=\eta\sqrt p$. Recall that $\dim Q=\ell>2p=\dim X$
and $h_0^2+r\eta^2=1$. Let $E$ be the set of challenges and $W$
the set of witnesses as defined there, using height $h_0$.
Keep the main parts $E\cup S$ and $W\cup S$ unchanged.
For a subspace $U$ write $S(U)$ for its unit sphere. At the
auxiliary centers $c_0,c_1,\dots,c_\ell$ of that section, take
the new parts
\begin{equation}\label{gg:forward}
 A_c=c+\big(\{0\}\cup S(Q)\big),\qquad
 B_c=c+aS(X).
\end{equation}
Add a final center with two different radial levels in its target:
\begin{equation}\label{gg:reverse}
 c_* = c_0+1000(\ell+1)e_1,\qquad
 A_{c_*}=c_*+aS(X)+S(Q),\qquad
 B_{c_*}=c_*+\big(S(Q)\cup 2S(Q)\big).
\end{equation}
The terms $aS(X)$ can be described by a squared norm equation with
rational right hand side. Let $A,B$ be the resulting unions.

The sum of the two spheres in the last moving part is an orthogonal
product, described by two separate squared norm constraints.

Suppose $x_*$ wins~\eqref{eq:geo-source}. Translate by
$t=\eta x_*$ in $X$. At each forward center a point $c+u+t$
with $u\in S(Q)$ lies at distance one from $c+t\in B_c$.
The translated center covers the reverse direction since two points
of $aS(X)$ are at distance at most $2a<1$. At $c_*$ the translated product contains $c_*+S(Q)$
and lies within $2a$ of it. This covers the outer sphere within one
and also proves the forward comparison there. The main-part calculation is the one in
Lemma~\ref{lem:geo-marks}. In particular the distance from a
translated challenge to its intended witness is exactly one.
Thus a translation suffices for the symmetric test.

We record the correspondence of the centers, including under changes
of scale. We use the same argument for a second construction below.

\begin{lemma}\label{gg:labels}
Suppose two compact configurations use the centers
$0,c_0,\dots,c_\ell,c_*$ just given, with each center supporting
a nonempty part inside its radius-two ball. Let
$g(v)=\lambda Ov+t$ be a similarity. If either
\[
 \lambda=1,\quad h(gA,B)\le1,
 \qquad\text{or}\qquad d_H(gA,B)\le1 ,
\]
then every matched pair at distance at most one belongs to parts
with equal labels. The statement persists after adding zero coordinates.
\end{lemma}
\begin{proof}
Let $L$ be the diameter of the set of centers. The diameters of
$A,B$ each differ from $L$ by at most four. Symmetric coverage
gives $|\lambda\operatorname{diam}A-\operatorname{diam}B|\le2$.
Thus in both cases
\[
 |\lambda-1|\le 10/(L-4),\qquad 9/10<\lambda<11/10 .
\]
Matched centers are at distance at most
$2\lambda+1+2<6$ after moving the first. Every moving center has
a match by directed coverage. The separations of at least $100$
before scaling imply uniqueness and injectivity of the center
assignment, which is therefore bijective. Distances between labels
before transformation differ from those between their images by at
most $12+10L/(L-4)<24$.

The unique pair of labels at distance $100$ is $\{0,c_0\}$ and all
other distances are at least $1000$. The distances to this pair,
taking the minimum, are $1000j$ for $c_j$ and $1000(\ell+1)$
for $c_*$. They distinguish all the other labels with room to
spare. Finally $c_1$ distinguishes $0$ from $c_0$ by a difference
of $100$. This proves the lemma.
\end{proof}

\begin{lemma}\label{gg:translate}
For the configurations~\eqref{gg:forward}--\eqref{gg:reverse},
directed coverage at distance one by a rigid motion implies
truth of~\eqref{eq:geo-source}. Symmetric coverage at distance
one by a similarity also implies truth, and forces scale one.
Both converses to the construction work in every larger ambient
space under common zero padding.
\end{lemma}
\begin{proof}
By Lemma~\ref{gg:labels} all matches respect the parts. Write $P$
for projection on $X^\perp$ in the possibly larger ambient space.
Choose a unit vector $u\in OQ\cap X^\perp$, possible since
$\ell>\dim X$. At each forward center both $g(c)\pm\lambda u$
are within one of $c+X$. Adding the two squared inequalities gives
\begin{equation}\label{gg:pin}
 \|P(g(c)-c)\|^2+\lambda^2\le1.
\end{equation}
If reverse coverage is available, choose a unit vector
$v\in Q\cap(OX)^\perp$. The width of $g(A_{c_*})$ in direction
$v$ is at most $2\lambda$ since the $OX$ factor contributes zero.
The target contains $c_*\pm2v$. Covering both within one forces
width at least two. Thus $\lambda\ge1$, and~\eqref{gg:pin}
forces equality. For directed rigid motions the scale is fixed.

Once $\lambda=1$, equation~\eqref{gg:pin} gives $P(g(c)-c)=0$
at every forward center. Subtraction using $c_j-c_0$ gives
$POe_j=e_j$. Since $Oe_j$ is a unit vector, $Oe_j=e_j$.
This fixes $Q$ pointwise and puts $t$ in $X$. A moved challenge
has last coordinate zero and cannot use $S$. Its squared distance
to a witness is
\[
 1+\|t-\eta x'\|^2+\eta^2\|y-y'\|^2 .
\]
Thus $t/\eta$ supplies one common winning choice.
\end{proof}

\subsection{A construction with the origin fixed}

Keep $W$ and both copies of $S$, but give all challenges the same
nonzero $X$ coordinate $v_0=\eta x_0$, where $x_0$ is the product
of $p$ copies of $(1,0)$. At every forward center use
\[
 A_c=c+S(Q),\qquad B_c=\{c\}.
\]
At $c_*$ use $A_{c_*}=c_*+S(Q)$ and $B_{c_*}=c_*+2S(Q)$.
The locations of the centers force their labels exactly as before.
If there is a winning $x_*$, choose a rotation of $X$ sending
$v_0$ to $\eta x_*$. Both vectors have norm $a$ and $\dim X\ge2$,
so a determinant-one transformation suffices. Extend it by the
identity on $Q$. It fixes $S$ and all moving marker parts setwise.
The transformed challenges now have the desired witnesses.
To check reverse coverage of $W$ by $S$, the squared distance using
the same $y$ is $a^2+r\eta^2+(3/2-h_0)^2<1$.

In the converse, at a forward marker, mapping a sphere of radius
$\lambda$ within one of the single target center gives
\[
 \|g(c)-c\|^2+\lambda^2\le1
\]
by the two antipodes calculation. If the comparison is symmetric,
the outer sphere at $c_*$ requires a moving part of diameter at
least two, so $\lambda\ge1$. For directed rigid motions the scale
is again fixed. Consequently $g(c)=c$ at all forward centers.
Their differences span $Q$, so $O$ fixes $Q$ and $t=0$. The
transformed $X$ coordinate $Ov_0$ of a challenge lies in $Q^\perp$.
The distance calculation in Lemma~\ref{gg:translate}, with $Ov_0$
in place of $t$, forces this vector into the original $X$ and
recovers a winning choice. The argument applies in every larger
ambient space.

The two constructions differ only in how they store the first
existential choice. One uses the displacement of the origin and
the other the image of a prescribed vector. In particular, a
reduction allowing translations cannot simply be reused for linear
orthogonal maps by dropping the translation variables.

\subsection{A separation estimate in arbitrary ambient dimension}
\label{gg:padding}

Here and in the next two sections, call a pair positive or negative
according to the truth of the starting sentence. Denote the original
ambient dimension by $D$. For a nonempty compact pair the directed
rigid-motion infimum is attained. In fact the images of one fixed
source point along a minimizing sequence are bounded, and the
orthogonal matrices lie in a compact group. Passing to a subsequence
and using uniform convergence on the source proves attainment. For
symmetric similarities on the displayed inputs, an infimum at most
one is likewise attained. Along a minimizing sequence of costs at
most two,
\[
 \operatorname{diam}B-4\le
 \lambda\operatorname{diam}A\le\operatorname{diam}B+4 .
\]
Both diameters exceed $90$. This bounds the scales from above and
away from zero, so the same compactness argument applies.

Consequently in dimension $2D+1$ the following two assertions
are false for all sufficiently small $u>0$ on a negative input:
\begin{enumerate}
\item some rigid motion gives $h(gA,B)\le1+u$,
\item some similarity gives $d_H(gA,B)\le1+u$.
\end{enumerate}
Apply Lemma~\ref{lem:sample} to these assertions with $u$ free.
Taking the longer chain, and length at least two, gives
\[
 \delta=2^{-2^j},\qquad 0<\delta\le 1/16 .
\]
The length $j$ is computable from the syntax in polynomial time
on both positive and negative inputs. We do not need to know
which case holds. On negative inputs both assertions fail at
$\delta$. The same is true in every larger or smaller common
zero padding of the original space: the original target subspace,
the orthogonal image of the original source subspace and the
translation vector span at most $2D+1$ dimensions. Embed their
span isometrically into that test dimension fixing the target
subspace and extend the source isometry to its orthogonal group.
Multiplying by a scalar does not require another dimension.
This reproduces all relevant distances.

Write $s=1-\delta/2$. Replacing $A,B$ by $sA,sB$ gives a cost
at most $1-\delta/2$ in the positive case under the intended
translations or rotations, and cost greater than
\[
 s(1+\delta)=1+\delta(1-\delta)/2>1+\delta/3
\]
in the negative case even under the two larger classes above.
For implementation one adjoins identical coordinates to the two
sets enforcing the unique squaring chain for $\delta$ and uses
$s^2P(v/s)$ for each quadratic equation $P(v)=0$ as in
Theorem~\ref{thm:matching}. In the positive case a linear
orthogonal map can act identically on the appended coordinates.
For soundness a common translation removing these coordinates
is legitimate because the negative tests allow translations.
This proves Theorem~\ref{gg:groups}. The two-sided estimates
also specify the amount of error available for changing the
geometry of the input sets. The separation need not be inverse
polynomial in the input length.

\section{Matching nonsingular compact quartics}
\label{gg:quartics}

A disjunction of quadratic systems is convenient for assembling
the different parts of a configuration. Multiplying the defining
equations can give large degree. Introducing unscaled variables
that select a branch can change the distance by more than the
entire separation of the instances. We give a conversion that
controls the distance, degree and regularity at the same time.

\begin{theorem}\label{gg:regular}
All hardness statements of Theorem~\ref{gg:groups} hold with each
input given by one polynomial $P$ of degree at most four with
integer coefficients, in any of the following three formats.
\begin{enumerate}
\item A compact zero set of a sum of squares of quadratics.
\item A nonempty compact hypersurface $P=0$ with $\nabla P$
nowhere zero on the real zero set.
\item A nonempty compact sublevel set $P\le0$ equal to the
closure of its interior and with smooth boundary $P=0$.
\end{enumerate}
In the last two cases the polynomial can be chosen coercive.
The hard instances have optimum strictly on the prescribed side
of one, for either comparison. Smoothness here is over the reals.
\end{theorem}

We prove two construction lemmas. The first encodes a finite union
without affecting the coordinates that have already been placed.
The second thickens a zero set without having to put a number with
an exponentially long binary expansion in the output coefficients.

\subsection{Encoding a disjunction by short auxiliary coordinates}

Let $C\subset\R^D$ be either of the two original configurations of
Section~\ref{gg:motions} before contraction. Choose the same rational
integer $R\ge10$ for both inputs, with $\|v\|\le R$ for all their
points. For instance $R=10000(\ell+2)$ works. Write the part
descriptions, expanding the disjunctions, as
\[
 C=\bigcup_{i=1}^{m}\{v:P_{ij}(v)=0\text{ for all }j\},
 \qquad \deg P_{ij}\le2 .
\]
Empty parts cause no difficulty. Denote by
$P_{ij}^{\rm hom}(v,u)$ the homogenization to degree two, even
for linear equations. Include variables $b_0,\ldots,b_j$ for the
common chain of Section~\ref{gg:padding}, using $j$ for its length
independently of the indices on polynomials. In the following
description use $s=1-b_j/2$ and
$\tau=b_j/(1000(R+1))$. The base equations for $b$ are included.

\begin{lemma}\label{gg:disjunction}
There is a nonnegative quartic $P_C$ of polynomial description
length such that its zero set $Z_C$ is within Hausdorff distance
$\delta/100$ of the copy of $sC$ with the chain $b$ fixed and
all further coordinates zero. All sufficiently small nonnegative
sublevels of $P_C$ are compact. The two outputs may be taken in
the same dimension with the same positions for the chain.
\end{lemma}

\begin{proof}
Use $v$ for the new base point. For each branch use a selector
$e_i$, a vector $w_i$ and a scalar $u_i$. Require
\begin{align*}
 &\sum_i e_i=\tau,\qquad e_i(e_i-\tau)=0,\\
 &w_i=e_i v,\qquad u_i=e_i s,\qquad
 P_{ij}^{\rm hom}(w_i,u_i)=0\quad\text{for each equation in branch }i .
\end{align*}
All the equations are quadratic or linear with polynomial bit size
because $s,\tau$ are affine expressions in chain coordinates.
Clear positive denominators separately and sum the squares of the
residuals, including the chain equations. There is exactly one
active branch. For it the last group of equations is
$\tau^2s^2 P_{ij}(v/s)=0$. The inactive branches impose no
restriction. In particular $v$ runs over exactly $sC$, including
all points of intersections of parts. The added branch coordinates
have total squared norm at most $\tau^2(R^2+2)$, proving the
claimed Hausdorff bound in both directions. The shorter list of
variables can be padded by equations setting the unused coordinates
to zero.

To prove compactness of small sublevels we must exclude sequences
escaping to infinity along which all residuals converge to zero.
Suppose such a sequence exists. The chain equations force convergence
of $b$ to the fixed chain, one coordinate at a time. The selector
equations bound all $e_i$ and, after passage to a subsequence, the
selectors converge to a legal choice. For the selected branch $i$,
the scalar $u_i$ tends to $\tau s\ne0$, where now $s,\tau$ have
their exact values. Each of our original parts, including a
possibly empty witness part, is described with separate norm
constraints and fixed coordinates. We may explicitly add to each
part an equation
\[
 \|v-d_i\|^2=R_i^2
\]
in its original coordinates. Indeed the main parts have their own
constant squared norms by the circle products. The centers, the
spheres and the product of orthogonal spheres have constant
squared radius about their respective centers. All centers and
squared radii have polynomial bit descriptions. We take this
equation as part of the construction before homogenizing.
The resulting residual
$\|w_i-u_i d_i\|^2-R_i^2u_i^2$ bounds $w_i$ along the sequence.
Then $w_i-e_i v\to0$ bounds $v$ since $e_i$ stays away from zero.
All remaining coordinates are now bounded by their own equations.
This contradicts escape to infinity. If no small sublevel were
bounded, one could choose points of norm exceeding $n$ and value
at most $1/n$ for every $n$. This proves the assertion since the
sublevels are closed.
\end{proof}

\begin{lemma}\label{gg:coercive}
In Lemma~\ref{gg:disjunction} we may in addition make $P_C$
coercive by adjoining another common fixed list of coordinates
to both outputs and to the comparison copies of $sC$.
\end{lemma}
\begin{proof}
Adjoin the chain $H_0=2$, $H_{i+1}=H_i^2$ for $0\le i<j$ and
the vector equation
\[
 v=1000(R+1) H_j\sum_i w_i .
\]
It holds at every exact solution since $H_j=1/\delta$ and
$\sum_i w_i=\tau v$. The large coordinates are identical on
both zero sets and the chain starts at an integer of constant
size. Add squares of the new residuals. On any fixed finite
sublevel all $b_i,H_i$ are bounded by forward induction, so all
$e_i,u_i$ are bounded as well. Each $w_i$ is bounded by the
homogenized squared radius equation in its own branch. The new
vector equation now bounds $v$ without needing any selector to
be bounded away from zero. Thus every sublevel is bounded.
\end{proof}

The size of a common offset in this argument affects neither the
positive witness nor the soundness estimate. A positive translation
is zero on the new coordinates and a positive rotation fixes them.
For negative instances we always compare against a group allowing
translations. Conjugating by a common translation in these coordinates
keeps that group unchanged. In particular no rational approximation
to a large offset has to be stored in the output.

\subsection{Small regular neighborhoods with short coefficients}

We need a neighborhood in the Euclidean metric of the final input
space, including all the variables used to specify the size of the
neighborhood. Using a fixed chain of extra coordinates would leave
the construction inside a proper affine subspace. Instead, the
chain can vary slightly and its last coordinate supplies the
thickness. The next lemma gives explicit control of the change of
that coordinate and of the gradient on the new boundary.

\begin{lemma}\label{gg:neighborhood}
Let $P$ be a nonnegative coercive polynomial of degree at most
four with rational coefficients and nonempty zero set $Z$. Given
a chain length $j\ge2$, put $\delta=2^{-2^j}$. In polynomial
time in the description length and $j$ one can form a coercive
quartic $G(x,y)$ such that $0$ is a regular value,
$\{G<0\}\ne\varnothing$, and both
\[
 \{G=0\},\quad \{G\le0\}
\]
are at Hausdorff distance at most $\delta/100$ from $Z\times\{d\}$.
Here $d$ is an initial segment of $(2^{-2^i})_{i\ge0}$. For two
inputs one can use exactly the same $d$.
\end{lemma}

\begin{proof}
First choose an integer $m\ge1$ such that
$\epsilon=2^{-2^m}\le\delta/10000$ and
\begin{align}
 P(x)\le\epsilon&\ \Longrightarrow\
   \exists z\in Z\quad \|x-z\|\le\delta/1000,\label{gg:escape}\\
 0<P(x)\le\epsilon&\ \Longrightarrow\
   \nabla P(x)\ne0 .\label{gg:sard}
\end{align}
For existence of the first bound, points of value at most one
are in a compact set. A sequence violating the conclusion with
values tending to zero would have a limit point in $Z$.
For the second, the critical values form a semialgebraic subset
of the line by projection. By Sard's theorem~\cite{SardGeo} it
has measure zero, so it is finite. This argument also covers a
singular or positive-dimensional zero set. For the size bound,
each assertion, universally quantified in $x$ and with $\epsilon$
replaced by a positive variable, has a fixed number of blocks.
The number $\delta$ in the first one is specified by a unique
chain of length $j$. The partial derivatives can be expanded with
polynomial cost. Lemma~\ref{lem:sample} therefore supplies $m$
of polynomial size. All the tests are preserved by decreasing
$\epsilon$, so for a pair of polynomials we may use the larger
of the resulting lengths.

Put $d_i=2^{-2^i}$ for $0\le i\le m$. Define a map $F$ on
$\R^{m+1}$ and a constant $M$ by
\[
 F_0(y)=y_0-1/2,\qquad F_{i+1}(y)=y_{i+1}-y_i^2,\qquad
 M=100(m+1)4^{m+1}.
\]
Set
\begin{equation}\label{gg:thin}
 G(x,y)=M^2\big(P(x)+\|F(y)\|^2\big)+y_m^4-y_m^2 .
\end{equation}
The last two terms together are bounded below by $-1/4$.
Bounded $\|F(y)\|$ implies bounded $y$ by forward induction, so
$G$ is coercive. The degree is at most four and $M$ has only
$O(m)$ bits. At $(z,d)$ for $z\in Z$ its value is strictly
negative. Increasing $y_m$ alone to $2\epsilon$ gives a positive
value, since the penalty for the last residual is then
$M^2\epsilon^2$. Thus every point of $Z\times\{d\}$ is within
$\epsilon$ of the zero set and lies inside the sublevel.

Conversely, write $u=y_m$ at a point with $G\le0$. Then
\[
 |u|\le1,\qquad \|F(y)\|\le |u|/M,\qquad P(x)\le u^2/M^2 .
\]
Backward induction using $y_i^2\le |y_{i+1}|+1/M$ gives
$|y_i|\le2$. Subtraction of the exact chain now gives
\[
 |y_i-d_i|\le \frac{|u|}{M}\sum_{a=0}^i4^a
 \le 4^{i+1}|u|/M .
\]
Taking $i=m$ shows $|u|\le2\epsilon$, and the bound on the
whole vector is $\|y-d\|\le\epsilon$. In particular $u$ cannot
be zero, since that would imply $y=d$. Now $P(x)\le\epsilon$
and~\eqref{gg:escape} gives the estimate claimed for both sets.

At a point with $G=0$ and $P(x)>0$, equation~\eqref{gg:sard}
ensures a nonzero $x$ derivative. If $P(x)=0$, let $v$ be the
unique solution of $DF(y)v=-F(y)$. The matrix is lower triangular
with diagonal entries one. The recurrence
$v_0=-F_0(y)$, $v_{i+1}=2y_i v_i-F_{i+1}(y)$ gives
$|v_m|\le4^{m+1}|u|/M$. The derivative in direction $(0,v)$
equals
\[
 -2M^2\|F(y)\|^2+(4u^3-2u)v_m
 =-2u^2(1-u^2)+(4u^3-2u)v_m .
\]
Since $0<|u|\le2\epsilon<1/4$, the first term is at most
$-u^2$ and the absolute value of the second is at most
$2u^2/100$. This proves regularity. Clearing denominators by
a common positive multiple preserves all conclusions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gg:regular}]
Use the contracted copies of Section~\ref{gg:padding} with
the common offsets and zero coordinates prescribed by
Lemmas~\ref{gg:disjunction} and~\ref{gg:coercive}. For the
second and third claims apply Lemma~\ref{gg:neighborhood} to
the resulting polynomials. The implicit function theorem gives
the asserted boundary description and shows that each boundary
point is approached by points of the interior. For the first
claim stop at the sum of squares. In every case the final pair
is obtained from the comparison copies by changing each set by
at most $\rho=\delta/50$ in Hausdorff distance.

For any similarity $g$ of scale $\lambda$ and either cost $c$
we have
\[
 |c(gA_1,B_1)-c(gA_2,B_2)|
 \le \lambda d_H(A_1,A_2)+d_H(B_1,B_2).
\]
Indeed choose nearby source points, move them by $g$ and use
nearby target points. Interchanging the pairs gives the other
inequality. Thus a positive witness still has cost at most
$1-\delta/2+2\rho<1$. In the negative case a rigid motion would
have cost greater than $1+\delta/3-2\rho$. For the symmetric
similarity case it suffices to consider costs at most two.
The two diameters still lie between $s(L-4)-2\rho$ and
$s(L+4)+2\rho$ with $L$ as in Lemma~\ref{gg:labels}. Consequently
any such scale is at most two by the diameter inequality.
The cost is then greater than $1+\delta/3-3\rho$. These
strict bounds give the conclusion for infima as well.
\end{proof}

\begin{remark}
The distinction between the first and the second descriptions
can already be seen in the derivative. A sum of squares vanishes
only at a common zero of its summands, where its gradient
vanishes as well. The perturbation in~\eqref{gg:thin} creates a
new regular level while preserving the degree bound. Also, in
dimension at least two a real polynomial of odd degree has an
unbounded real zero set. Choose antipodal directions where its
highest homogeneous part has opposite signs. Every sufficiently
large sphere then has points of opposite sign and is connected.
Thus there is no intervening cubic degree for compact hypersurfaces
between the quadratic and quartic cases.
\end{remark}

\section{Matching compact star-shaped sets}\label{gg:star}

The examples with separated parts raise a topological question.
Is it essential that a motion match different connected components
of its source to different components of its target? We give a
construction with a common center of star-shapedness. It uses
the directed estimate from Section~\ref{gg:padding} even for a
symmetric comparison.

\begin{theorem}\label{gg:cones}
All the threshold problems of Theorem~\ref{gg:groups} remain
$\Sigma_3\R$-complete for compact semialgebraic sets star-shaped
about the origin, given by Boolean combinations of quadratic
conditions. In particular both inputs may be required to be
path connected and contractible.
\end{theorem}

For $C$ in a Euclidean space $V$, adjoin an orthogonal space $U$
with a vector $u$ of length $L$. Write
\[
 K(C)=\{s(a+u):a\in C,\ 0\le s\le1\}\subset V\oplus U.
\]
Here the same $u$ is used on both sides. The end at height $L$
is the original set up to translation. The construction adds
many possible matches at smaller heights. Two issues arise for
a converse. A motion might exchange the ends, or tilt the axis
by an angle small enough to allow matching of the endpoints but
large enough to shift a point on the top by a substantial distance.
We quantify both effects.

\begin{lemma}\label{gg:axis}
Suppose $A,B$ are nonempty compact subsets of the radius $R$
ball in $V$, with $R\ge10$. Suppose further that for every affine
line in $V\oplus U$ some point of $A$ has distance greater than
four to the line. Let $L\ge 1000 R^2$. If $g(v)=\mu Ov+t$
satisfies either
\[
 \mu=1,\quad h(gK(A),K(B))\le1,
 \qquad\text{or}\qquad
 \mu>0,\quad d_H(gK(A),K(B))\le1 ,
\]
then there is a rigid motion $f$ of $u^\perp$ with
\[
 h(fA,B)\le1+100 R^2/L.
\]
In the other direction, if a rigid motion $a\mapsto O_0a+t_0$
of $V$ achieves cost at most $\gamma$ for $A,B$ with
$\|t_0\|\le\gamma$, its extension by the identity on $U$
achieves cost at most $\gamma$ for $K(A),K(B)$. This holds for
either cost.
\end{lemma}

\begin{proof}
For the last assertion take a matched pair $a,b$ and use the
same parameter $s$ for both points on the segments. The new
difference is
\[
 s(O_0a+t_0-b)+(1-s)t_0 .
\]
Convexity of the norm proves the bound, also for pairs chosen
in the reverse direction.

For the converse put $e=u/L$ and let $P$ project onto $e^\perp$.
Both diameters lie in $[L,L+2R]$ by comparing the axial and
transverse coordinates. The symmetric hypothesis bounds the
difference of the scaled and target diameters by two. Thus in
both cases
\[
 |\mu-1|\le(2R+2)/L,\qquad 9/10<\mu<11/10.
\]
Choose one match for the origin, with
$\|t-s_0(b_0+u)\|\le1$. For each $a\in A$ choose a match
$s_a(b_a+u)$ within one of $g(a+u)$. Subtracting the two
error vectors gives
\begin{equation}\label{gg:diff}
 \|\mu O(a+u)-(s_a-s_0)u-s_a b_a+s_0 b_0\|\le2 .
\end{equation}
The leftmost vector inside the norm has length at least
$\mu L$. Consequently $|s_a-s_0|\ge 1-10R/L$ for all $a$.
Write $\alpha=10R/L$. The fixed number $s_0$ must lie either
in $[0,\alpha]$ with every $s_a\ge1-\alpha$ or in
$[1-\alpha,1]$ with every $s_a\le\alpha$. In the latter case
all $g(a+u)$ lie within $1+\alpha R$ of the axis $\R e$.
Pulling back this line by $g$ and subtracting $u$ would put all
of $A$ within $(1+\alpha R)/\mu<4$ of a line. This contradicts
the hypothesis.

We now have $s_0\le\alpha$ and $s_a\ge1-\alpha$. It follows
from~\eqref{gg:diff} that
\[
 \|\mu Oe-e\|
 \le 2\alpha+(2+\mu R+2R)/L\le30R/L .
\]
In particular $\|Oe-e\|\le40R/L$. Take the planar rotation
$J$ carrying $Oe$ to $e$ in their span and fixing the orthogonal
complement, using the identity if they coincide. Its operator
distance from the identity equals $\|Oe-e\|$, as is seen from
the two-dimensional rotation matrix. Since $JO$ fixes $e$,
set
\[
 f(a)=JOa+P g(u),\qquad a\in e^\perp .
\]
This is a rigid motion of $e^\perp$. The top matches, projected
onto this space, give
$\|\mu POa+P g(u)-s_a b_a\|\le1$. Hence
\begin{align*}
 \|f(a)-b_a\|
 &\le1+\|P(J-\mu I)Oa\|+(1-s_a)\|b_a\| \\
 &\le1+(40R/L+|\mu-1|)R+\alpha R
 \le1+100R^2/L .
\end{align*}
The translation $P g(u)$ absorbs the entire transverse displacement
of the top center, which need not be small. Only the bounded
vectors $a$ enter the rotation error.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gg:cones}]
Let $A,B$ now be the contracted configurations at the end of
Section~\ref{gg:padding}, including the common coordinates that
give the contraction factor. Take the construction that uses
rotations for linear orthogonal matching and the construction
that uses translations for the other cases. Increase the
integer bound $R$ on the norms if needed to cover the common
coordinates. It has polynomial bit length.

The source satisfies the line hypothesis in every enlargement
of the ambient space. Indeed select one point from each part
at $c_0,c_1,c_2$. The differences from the first point are
within four of $1000s e_1$ and $2000s e_2$, respectively, where
$s=1-\delta/2$. If the three points were within four of one
line, each difference would have orthogonal projection of length
at most eight onto the complement of its direction. The unit
vectors $e_1,e_2$ would each have distance at most $12/(1000s)$
from a single one-dimensional subspace. This contradicts the
bound of one on the sum of squared projections of two orthonormal
vectors onto that subspace.

Choose $u=(1,2,2^2,2^4,\ldots,2^{2^l})$ with
$L=\|u\|\ge 10^6R^2/\delta$. A polynomial length $l$ suffices,
for example $j+10$ plus twice the bit length of $R$. No coordinate
of large bit length is written out. Use a variable $\sigma$ for
the first axial coordinate, followed by $v_0,\ldots,v_l$, and
impose
\[
 0<\sigma\le1,\qquad v_0=2\sigma,\qquad
 \sigma v_{i+1}=v_i^2 .
\]
For the transverse variables $w$ impose the conditions of $A$
or $B$ at $w/\sigma$, homogenized to degree two. This describes
the desired set away from the origin. Add the origin as one
extra alternative. Explicitly treating $\sigma=0$ prevents
spurious solutions of the homogenized equations there.

In a positive instance the original motion has displacement of
the origin less than $1/10$ and cost at most $1-\delta/2$.
The extension in Lemma~\ref{gg:axis} gives the same upper bound,
respecting determinant and translation restrictions. In a
negative instance a cost at most one would yield a rigid motion
of a padded space of directed cost at most $1+100R^2/L$.
This is less than $1+\delta/3$, contradicting
Section~\ref{gg:padding}. An infimum at most one would be
attained by compactness as there, since the new diameters are
at least $L$ and the similarity comparison is symmetric.
The sets are compact as continuous images of compact products,
and radial contraction to the origin is a contraction within
each set. This proves all the assertions.
\end{proof}

\begin{remark}
The proof uses only one direction of the matches at the top.
In a symmetric similarity comparison the other direction is
needed to control the scale via the diameter. The estimate also
explains why one can use a space $U$ of growing dimension to
represent a long vector. The orthogonal complement of the vector
contains extra dimensions, and the soundness result under arbitrary
common padding is exactly what allows the projected comparison
in that complement.
\end{remark}

\section{Shattering by subspaces and great spheres}
\label{gg:vc}

The hard families in Theorem~\ref{thm:shattering} have finite
members. For a connected member it is possible to use the extra
points to test several bits at once. We show that this freedom
still permits exact control of the VC dimension. We also estimate
how many patterns can occur on a sample that fails to be shattered.
Throughout this section the input specifies a family by a formula
in a point and a parameter, as in Theorem~\ref{thm:shattering}.
The parameter may include the witness for a Boolean formula. A
single parameter is used simultaneously at every point of a sample.

\begin{theorem}\label{gg:vcsphere}
The VC threshold problem is polynomial-time many-one equivalent
to truth of~\eqref{eq:geo-mixed} under each of the following
restrictions.
\begin{enumerate}
\item The family is given by one nonnegative integer polynomial
equation of degree at most four. Every nonempty member is a
great sphere of the same positive dimension on the unit sphere.
\item The parameter domain is given explicitly by quadratic
equations. Every admissible parameter gives a great sphere of
the same positive dimension, with membership given by quadratic
equations in points and parameters.
\item Every member is a linear subspace, with membership given by
a single nonnegative integer polynomial equation of degree at most
six. The nonzero subspaces have the same dimension.
\end{enumerate}
In particular, in the third assertion every member is nonempty
and convex. The dimensions in these restrictions may grow with
the input.
\end{theorem}

\subsection{Subspaces specified by binary choices}

Take an instance of~\eqref{eq:geo-mixed} with $k\ge1$, padding
by an unused universal bit if necessary. Add $l\ge1$ further
bits and a distinguished bit of index zero. Put $K=1+k+l$.
For $x\in\R^p$ let $\mathcal M_x$ consist of the masks
$b\in\{0,1\}^{K}$ satisfying
\begin{equation}\label{gg:masks}
 b_0=0\quad\text{or}\quad
 \exists z\quad \psi(x,(b_1,\ldots,b_k),z).
\end{equation}
All masks with $b_0=0$ are present, and $x$ is a winning choice
precisely when $\mathcal M_x$ contains all masks. Otherwise at
least $2^l$ masks are missing, since the last $l$ bits are free.

Use the injective sphere map $\iota(x)=(2x,\|x\|^2-1)/(1+\|x\|^2)$.
For each $0\le i<K$ and $a\in\{0,1\}$ take mutually orthogonal
coordinate blocks $(q_{ia},w_{ia})\in\R\oplus\R^{p+1}$. In
this Euclidean space define $V(x,b)$ by the equations
\begin{equation}\label{gg:graph}
 w_{ia}=q_{ia}\iota(x),\qquad
 b_i q_{i0}=0,\qquad (1-b_i)q_{i1}=0 .
\end{equation}
Exactly one scalar per pair is free. The result is the direct
orthogonal sum of $K$ lines, one in each selected block. Let
$D(x,b)$ be its intersection with the unit sphere. This is a
great sphere of dimension $K-1$. The parameter domain for the
moment consists of all $x$ and $b\in\mathcal M_x$.

If a nonzero point belongs to such a space, one of its scalars
$q_{ia}$ is nonzero, and $w_{ia}/q_{ia}$ determines $\iota(x)$.
The inverse recovers $x$ by dividing the first $p$ coordinates
by one minus the last coordinate. Every nonzero scalar forces
$b_i=a$. Call the set of those indices the support of the point.
Thus a point that occurs in some member determines a unique $x$
and a nonempty set of bit requirements. Given this $x$, membership
in another member reduces to just those requirements. For the
great spheres we restrict this observation to unit points.

\begin{lemma}\label{gg:private}
The families of the $D(x,b)$ and of the $V(x,b)$ each have
VC dimension $K$ for true sentences and $K-1$ for false ones.
The same holds after adjoining the empty set to the former family
or the zero subspace to the latter.
\end{lemma}

\begin{proof}
On the sphere, for fixed $x$ take the unit vector in block
$(i,1)$ proportional to $(1,\iota(x))$, zero in all other
blocks. Membership reads exactly bit $b_i$. Taking all indices
other than zero gives a shattered sample of size $K-1$ by using
$b_0=0$. Taking every index works for a winning $x$. These
samples also work for the family of subspaces.

Conversely, a shattered sample of size $m\ge2$ consists of
nonzero points, since the origin belongs to all subspaces and
to none of the great spheres. The all-positive pattern implies
that all its points have a common $x$ and consistent requirements.
For each point, consider the pattern that excludes just that
point. Some other point is included, so the parameter still uses
the same $x$. At least one of the excluded point's requirements
must differ from the common all-positive assignment. This index
cannot occur at any other point. Thus every point has a private
index and $m\le K$.

If $m=K$, all indices are private and every point tests exactly
one bit. Potentially a missing mask could be concealed by using a
different $x$ for the all-negative pattern. But at most one mask
can be concealed this way. For a losing $x$ at least $2^l\ge2$
masks are missing. Hence a sample of size $K$ requires a winning
$x$. Adding the indicated exceptional members does not affect
the argument, since they cover no point of a shattered sample.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gg:vcsphere}]
Use the quadratic equations for parameter validity from the proof
of Theorem~\ref{thm:shattering}, with the extra bits constrained
by $b_i^2=b_i$. In detail, the parameter includes $x,b,z$, the
coordinates of $\iota(x)$ and the intermediate values of the
arithmetic and logical tests in~\eqref{gg:masks}. To compute the
sphere map use a variable $u$ for $\|x\|^2$, and multiply each
output coordinate by $1+u$ in its defining equation. Each
admissible pair $x,b$ admits such a parameter, and validity
implies admissibility. Denote all the validity residuals by
$R_j(\theta)$ in the full parameter vector $\theta$. The remaining
equations~\eqref{gg:graph} are quadratic in the joint variables.
Adding the equation for squared norm one gives the second
description. For the first, clear denominators and sum squares
of all the residuals, including validity. An invalid parameter
then defines the empty set.

For the third description remove the norm equation, retain
the graph equations, and replace the validity tests by
\[
 q_{ia}R_j(\theta)=0 \quad\text{for all }i,a,j .
\]
If any validity test fails, all scalars must vanish. The first
equation of~\eqref{gg:graph} then forces every vector coordinate
to vanish as well. The origin always satisfies all these
equations, regardless of the parameter. All residuals have
degree at most three, and the sum of their squares gives the
required degree-six description. In each construction the
expanded bit length is polynomial for $l=1$. Lemma~\ref{gg:private}
gives the reductions with threshold $K$.

For the upper reductions use Theorem~\ref{thm:shattering}.
In the case of a constrained parameter domain, conjoin validity
in the last existential block. The bound on sample size still
applies since restriction of the domain can only remove members
from the family defined by the point tests.
\end{proof}

\subsection{Counting missing patterns}

For a family $\mathcal F$ and a finite set $E$, its traces are
the distinct subsets $E\cap F$ for $F\in\mathcal F$. The
Sauer bound~\cite{gg:Sauer} controls trace counts using the VC
dimension alone. For our hard instances a dimension drop of
one would give only one missing trace on a sample of size $K$.
The description by bit requirements gives more information.

\begin{proposition}\label{gg:missing}
For a false sentence, on every sample of $K$ points the families
of Lemma~\ref{gg:private} realize at most
$2^K-2^l+1$ traces. This bound is attained for some false
sentences.
\end{proposition}

\begin{proof}
If some point is always absent or always present, half the
traces are missing. If some pair is never simultaneously
present, at least $2^{K-2}$ traces are missing. These estimates
suffice since $k\ge1$. Thus we can assume all points occur,
are nonzero, and have the same $x$ with pairwise consistent
requirements. If one point has at least two required indices,
there are at most $2^{K-2}$ masks giving a trace containing that
point. As $2^{K-1}$ traces would contain it in the full power
set, at least $2^{K-2}$ are missing. If two points have identical
singleton requirements, they can never be separated. This too
excludes at least $2^{K-2}$ patterns.

In the remaining case each point tests one index and all these
indices are distinct. The map from masks to potential traces is
a bijection, up to permutation and complementation of coordinates.
At least $2^l$ masks are missing for the common $x$, and all
other parameters can supply at most the empty trace. This gives
the stated bound.

For equality take $p=1$ and let $\psi$ exclude exactly one
word on the first $k$ bits, independently of $x,z$. At $x=0$
use one point per index, choosing the tested bit values to be
the complements of some missing mask. The corresponding empty
trace is absent at $x=0$ and is supplied at $x=1$. Exactly
$2^l-1$ traces remain missing.
\end{proof}

\begin{corollary}\label{gg:slack}
Given a semialgebraic family, a positive binary integer $n$ and
a nonnegative unary integer $m$, testing whether some $n$ distinct
points realize at least $2^n-m$ traces is polynomial-time many-one
equivalent to~\eqref{eq:geo-mixed}. Hardness holds for each fixed
$m$ and with each of the restrictions in Theorem~\ref{gg:vcsphere}.
\end{corollary}

\begin{proof}
For hardness choose $l\ge1$ with $2^l-1>m$ and use $n=K$.
The preceding proposition excludes all false instances.
In the upper reduction put $a=\lceil\log_2(m+1)\rceil$.
If $n>a$, every subset of size $n-a$ of a witnessing sample
is shattered. Indeed each pattern on that subset has $2^a>m$
extensions. Hence $n$ is bounded by $a$ plus the polynomial VC
bound of~\cite[Theorem~2.2]{GJ}, with the same size estimates as
in Theorem~\ref{thm:shattering}. Reject larger thresholds before
writing the sample. The first real block guesses the distinct
points and a list of at most $m$ exceptional patterns, encoded
by real bits with one extra activity bit per row. The universal
Boolean block selects a pattern. Require that it be listed in
an active row or that the final existential parameter realizes
that pattern at all the guessed points. Only polynomially many
variables and tests are needed because $m$ is unary. This
argument also handles $m\ge2^n$, when the only requirement is
existence of the distinct points.
\end{proof}

\section{Small local dimension and Lipschitz projections}
\label{gg:local}

For a nonempty semialgebraic set $X\subseteq\R^n$ put
\[
 \dim_x X=\min_{\rho>0}\dim(X\cap B(x,\rho)),\qquad
 d_{\min}(X)=\min_{x\in X}\dim_x X .
\]
Here $B$ denotes an open ball. For an empty set take $d_{\min}$
to be $+\infty$, so a finite upper threshold always asks for
a point. The dimension on the right is real semialgebraic
dimension. We use its standard properties from~\cite{gg:BCR},
including decomposition into smooth semialgebraic strata, the
dimension formula for products and invariance under semialgebraic
bijection. These local dimensions stabilize for small radii by
monotonicity and integrality. A nonempty zero-dimensional
semialgebraic set is finite, so $d_{\min}(X)=0$ is the existence
of an isolated point.

Koiran studied the complexity of real dimension~\cite{gg:Koiran}
and local dimensions for complex constructible sets~\cite{gg:complex}.
Here the real local dimension is minimized over the input set.
In particular a set of large global dimension can still satisfy
a very small threshold. The reduction to an existential choice
of a neighborhood followed by a universal test will use the freedom
to move the center of that neighborhood.

\begin{theorem}\label{gg:localmain}
Given a quantifier-free semialgebraic set $X\subseteq\R^n$ and
a nonnegative binary integer $d$, deciding $d_{\min}(X)\le d$
is $\Sigma_2\R$-complete. Hardness holds for every fixed $d$ on
nonempty compact zero sets of one nonnegative integer quartic.
Moreover, given any unary positive $m$ and unary nonnegative $d$,
one can reduce the problem of Theorem~\ref{thm:isolated} on its
hard instances to the following alternatives for such a zero set.
\begin{enumerate}
\item The minimum local dimension is $d$ and a connected component
is a smooth $d$-torus.
\item All points have local dimension at least $d+m$.
\end{enumerate}
The zero-dimensional torus means one point.
\end{theorem}

\subsection{A quantitative choice of coordinates}

For $I\subseteq\{1,\dots,n\}$ let $\pi_I$ be the projection
onto the indicated coordinates, allowing the empty set of
coordinates. We first give a geometric test whose coefficients
depend only on the ambient and proposed dimensions.

\begin{lemma}\label{gg:chart}
Let $0\le d\le n$. The following are equivalent.
\begin{enumerate}
\item $d_{\min}(X)\le d$.
\item Some nonempty relatively open subset of $X$ admits an
injective projection onto $d$ coordinates.
\item There are $x\in X$, $\rho>0$ and $I$ of size $r\le d$
such that all $y,z\in X\cap B(x,\rho)$ satisfy
\begin{equation}\label{gg:lip}
 \|y-z\|^2\le (1+4r(n-r))\|\pi_I y-\pi_I z\|^2 .
\end{equation}
\end{enumerate}
In the third assertion one may take $r=d_{\min}(X)$ when the
first assertion holds.
\end{lemma}

\begin{proof}
The third condition implies the second by adjoining arbitrary
extra coordinates. For the converse from the second to the first,
restrict to the intersection with a sufficiently small ball around
a point of the relatively open subset. This intersection is
semialgebraic even if the subset itself was arbitrary. Projection
gives a semialgebraic bijection with a subset of $\R^d$, so
the local dimension there is at most $d$.

Suppose the minimum is $r\le d$ and take a ball whose intersection
with $X$ has dimension $r$. When $r=0$ this intersection is
finite, and a smaller ball around one point proves the result.
For $r>0$ take a smooth semialgebraic stratification with the
frontier condition of the intersection. At a point of an
$r$-dimensional stratum a sufficiently small ball meets just
that stratum. Indeed a distinct stratum with that point in its
closure would have to be of larger dimension, and there are
only finitely many strata. Denote such a point by $x$ and the
local manifold by $M$.

Take an $n$ by $r$ matrix $A$ whose columns are a basis of
$T_x M$. Choose $I$ maximizing the absolute determinant of
the square matrix $A_I$ of rows in $I$. This determinant is
nonzero. By the inverse function theorem $M$ near $x$ is the
graph of a $C^1$ map $f$ over the $I$ coordinates with
\[
 Df(\pi_I x)=A_{I^c}A_I^{-1}.
\]
Each entry on the right is a quotient of a determinant with one
row replaced by the chosen determinant, up to sign. Maximality
bounds every entry by one in absolute value. On a smaller open
ball in the domain of $f$ the entries are bounded by two.
The Frobenius norm then bounds the operator norm by
$2\sqrt{r(n-r)}$. Integrating over the segment between two
projected points in that ball bounds the squared difference
of their remaining coordinates by $4r(n-r)$ times the squared
difference in the projected coordinates. Choose the ambient
ball about $x$ sufficiently small to stay in this graph and to
project inside the chosen domain ball. Adding the squared
difference in the projected coordinates gives~\eqref{gg:lip}.
For $r=n$ the complementary coordinate list is empty and the
inequality is immediate.
\end{proof}

\begin{remark}
The center need not be the first point witnessing the minimum
local dimension. For example the plane set $xy=0$ has local
dimension one at the origin, yet neither coordinate projection is
injective in any neighborhood there. Moving out along either
axis gives a suitable chart. Thus applying the lemma to a
prescribed center would change the problem. The determinant
choice also matters if a coefficient bound is desired. For a
line of large slope, projection onto the first coordinate is
injective but its inverse can have arbitrarily large Lipschitz
constant.
\end{remark}

\subsection{The two blocks and the dimension gap}

\begin{proof}[Proof of Theorem~\ref{gg:localmain}]
Replace $d$ by $\min(d,n)$, which preserves the condition even
for empty inputs. Guess $x\in X$, $\rho>0$ and $n$ selector
bits $a_i$ satisfying $a_i^2=a_i$ and $r=\sum_i a_i\le d$.
Universally choose $y,z$ and guard by membership of both in
$X\cap B(x,\rho)$. In the consequent of~\eqref{gg:lip} the
squared projected norm is the expression
\[
 \sum_{i=1}^n a_i(y_i-z_i)^2 .
\]
All new tests have polynomial description length and require
no additional quantifier block. Lemma~\ref{gg:chart} proves
the upper bound.

For hardness let $X=\{P=0\}$ be a nonempty compact hard input
of Theorem~\ref{thm:isolated}, where $P$ is nonnegative of
degree at most four. Form
\[
 Y=X^m\times(S^1)^d .
\]
A defining polynomial is
\[
 \sum_{i=1}^m P(x_i)+\sum_{j=1}^d (u_j^2+v_j^2-1)^2 .
\]
The description size is polynomial in the given unary lengths
and the size of $P$. At any point of $Y$,
\begin{equation}\label{gg:localprod}
 \dim_{(x_1,\ldots,x_m,w)}Y
   =d+\sum_{i=1}^m\dim_{x_i}X .
\end{equation}
Indeed a product of balls of radius $\rho/\sqrt{m+d}$ around
the factor coordinates lies inside the ball of radius $\rho$,
which in turn lies inside the product of balls of radius $\rho$.
Apply additivity of dimension on products and take $\rho$
small enough for all the factors to stabilize at both radii.

If $x$ is isolated in $X$, then $\{(x,\ldots,x)\}\times(S^1)^d$
is both open and closed in $Y$. It is connected, hence is a
connected component. Its local dimension is $d$, the smallest
possible by~\eqref{gg:localprod}. If $X$ has no isolated point,
each local dimension in the sum is at least one. This gives the
second alternative. Taking $m=1$ gives hardness for every fixed
$d$, proving the theorem.
\end{proof}

\begin{corollary}\label{gg:pure}
For every fixed $d\ge0$, testing whether every point of a
semialgebraic set has local dimension greater than $d$ is
$\Pi_2\R$-complete, even for the compact quartic inputs above.
The same lower bound holds under the promise that every local
dimension exceeds $d$ by at least $m$ in a positive instance
and a component is a smooth $d$-torus in a negative instance.
\end{corollary}
\begin{proof}
Complement the decision and the two alternatives of
Theorem~\ref{gg:localmain}.
\end{proof}

\begin{corollary}\label{gg:components}
For fixed $d\ge0$ it is $\Sigma_2\R$-hard to test for a
connected component of dimension at most $d$, and also to
test for a connected component semialgebraically homeomorphic
to $(S^1)^d$, on the same quartic inputs.
\end{corollary}
\begin{proof}
A compact semialgebraic set has finitely many connected
components, each semialgebraic and closed, hence relatively
open~\cite{gg:BCR}. In the second alternative of
Theorem~\ref{gg:localmain} every component therefore has
dimension at least $d+m$. A component semialgebraically
homeomorphic to a $d$-torus would have dimension $d$. The
first alternative supplies precisely the required component
for both tests.
\end{proof}

These last lower bounds do not use a general procedure for
recognizing the topology of components. A small smooth patch
can occur on a component of larger dimension. For example,
the union in the plane of a closed disk with a line segment
extending radially outwards from a boundary point has minimum
local dimension one and just one component of dimension two.
Thus the local certificate in Lemma~\ref{gg:chart} alone would
not establish upper bounds for the component questions.

\section{Consequences and limits}
The covering theorem separates two reasons that a finite test can
work. Dimension bounds the number of neighborhoods needed on true
instances. Elimination bounds the motion allowed on false instances.
Neither argument supplies a uniform positive margin for witnesses.
In particular the reduction gives a truth equivalence and makes no
claim of a continuous choice of witnesses on the original domain.

The normal forms use fixed alternation depth in two places. The
logarithms of the elimination bounds are polynomial at each step,
and a bounded number of polynomial increases in formula size can be
composed. A different argument would be needed for a uniform
polynomial size bound with an input-dependent number of blocks.
For the explicit-gap problem the finite rounding argument in
Theorem~\ref{qq:gaptheorem} does handle a variable number of blocks.
The tiny values in Section~\ref{qq:values} explain the difficulty
of using that argument on an exact sign test.

The sphere reduction leaves open how far the degree can be lowered
for a single equation. For matching, the use of specified Euclidean
embeddings is essential to the formulation here. The comparison with
optimization over arbitrary metric correspondences is a separate
question. The mixed universal block in shattering gives another
concrete distinction between two possible third-level tests.


\begin{thebibliography}{99}
\bibitem{Basu}
S.~Basu.
\newblock Algorithms in real algebraic geometry: a survey.
\newblock Survey manuscript, 2014, Theorem~2.27.
\newblock \href{https://www.math.purdue.edu/~sbasu/raag_survey2011_final-sep4-2014.pdf}{Author's version}.

\bibitem{BPR96}
S.~Basu, R.~Pollack and M.-F.~Roy.
\newblock On the combinatorial and algebraic complexity of quantifier elimination.
\newblock \emph{Journal of the ACM} \textbf{43} (1996), 1002--1045.
\newblock \href{https://doi.org/10.1145/235809.235813}{doi:10.1145/235809.235813}.

\bibitem{BPR}
S.~Basu, R.~Pollack and M.-F.~Roy.
\newblock \emph{Algorithms in Real Algebraic Geometry}.
\newblock Second edition, Algorithms and Computation in Mathematics 10,
Springer, 2006.
\newblock \href{https://doi.org/10.1007/3-540-33099-2}{doi:10.1007/3-540-33099-2}.

\bibitem{Coste}
M.~Coste.
\newblock \emph{An Introduction to O-Minimal Geometry}.
\newblock Lecture notes, Institut de Recherche Math\'ematique de Rennes,
1999, Theorem~3.22.

\bibitem{Escape}
J.~D'Costa, E.~Lefaucheux, E.~Neumann, J.~Ouaknine and J.~Worrell.
\newblock On the complexity of the escape problem for linear dynamical
systems over compact semialgebraic sets.
\newblock In \emph{MFCS 2021}, LIPIcs 202, article 33, 2021.
\newblock \href{https://doi.org/10.4230/LIPIcs.MFCS.2021.33}{doi:10.4230/LIPIcs.MFCS.2021.33}.

\bibitem{OW}
J.~Ouaknine and J.~Worrell.
\newblock Ultimate positivity is decidable for simple linear recurrence sequences.
\newblock \href{https://arxiv.org/abs/1309.1914}{arXiv:1309.1914},
Theorem~5.1 in the preprint.

\bibitem{SCM}
M.~Schaefer, J.~Cardinal and T.~Miltzow.
\newblock The existential theory of the reals as a complexity class: a compendium.
\newblock \href{https://arxiv.org/abs/2407.18006}{arXiv:2407.18006},
entries A43, A-Open3, A-Open5 and A-Open6.

\bibitem{SS}
M.~Schaefer and D.~\v{S}tefankovi\v{c}.
\newblock Beyond the existential theory of the reals.
\newblock \href{https://arxiv.org/abs/2210.00571v6}{arXiv:2210.00571v6},
corrected version, 2025.
\newblock Conjecture~1.5 and \S2.3.

\bibitem{BCgeo}
P.~B\"urgisser and F.~Cucker.
Exotic quantifiers, complexity classes, and complete problems.
\emph{Foundations of Computational Mathematics} \textbf{9} (2009), 135--170.
\href{https://doi.org/10.1007/s10208-007-9006-9}{doi:10.1007/s10208-007-9006-9}.

\bibitem{GJ}
P.~W.~Goldberg and M.~R.~Jerrum.
Bounding the Vapnik--Chervonenkis dimension of concept classes
parameterized by real numbers.
\emph{Machine Learning} \textbf{18} (1995), 131--148.
\href{https://doi.org/10.1023/A:1022847329178}{doi:10.1023/A:1022847329178}.

\bibitem{JKM}
P.~Jungeblut, L.~Kleist and T.~Miltzow.
The complexity of the Hausdorff distance.
\emph{Discrete \& Computational Geometry} \textbf{71} (2024), 177--213.
\href{https://doi.org/10.1007/s00454-023-00562-5}{doi:10.1007/s00454-023-00562-5}.

\bibitem{RockGeo}
R.~T.~Rockafellar.
\emph{Convex Analysis}.
Princeton Mathematical Series, vol.~28, Princeton University Press, 1970.

\bibitem{SardGeo}
A.~Sard.
The measure of the critical values of differentiable maps.
\emph{Bulletin of the American Mathematical Society}
\textbf{48} (1942), 883--890.
\href{https://doi.org/10.1090/S0002-9904-1942-07811-6}{doi:10.1090/S0002-9904-1942-07811-6}.

\bibitem{SchaeferVC}
M.~Schaefer.
Deciding the Vapnik--\v{C}ervonenkis dimension is $\Sigma^p_3$-complete.
\emph{Journal of Computer and System Sciences} \textbf{58} (1999), 177--182.
\href{https://doi.org/10.1006/jcss.1998.1602}{doi:10.1006/jcss.1998.1602}.

\bibitem{qqArea}
M.~G.~Dobbins, L.~Kleist, T.~Miltzow and P.~Rz\k{a}\.zewski.
\newblock Completeness for the complexity class $\forall\exists\R$
and area-universality.
\newblock \emph{Discrete \& Computational Geometry} \textbf{70}
(2023), 154--188.
\newblock \href{https://doi.org/10.1007/s00454-022-00381-0}{doi:10.1007/s00454-022-00381-0}.

\bibitem{qqPlanar}
C.~Ramya and P.~Shastri.
\newblock Lower bounds for planar arithmetic circuits.
\newblock In \emph{ITCS 2024}, LIPIcs 287, article 91, 2024.
\newblock \href{https://doi.org/10.4230/LIPIcs.ITCS.2024.91}{doi:10.4230/LIPIcs.ITCS.2024.91}.

\bibitem{qqError}
S.~Basu and A.~Mohammad-Nezhad.
\newblock Improved effective {\L}ojasiewicz inequality and applications.
\newblock \emph{Forum of Mathematics, Sigma} \textbf{12} (2024), e115.
\newblock \href{https://arxiv.org/abs/2211.10034}{arXiv:2211.10034}.

\bibitem{qqGAC}
S.~Gao, J.~Avigad and E.~Clarke.
\newblock $\delta$-decidability over the reals.
\newblock \href{https://arxiv.org/abs/1204.6671}{arXiv:1204.6671} (2012).

\bibitem{qqStock}
L.~J.~Stockmeyer.
\newblock The polynomial-time hierarchy.
\newblock \emph{Theoretical Computer Science} \textbf{3} (1976), 1--22.
\newblock \href{https://doi.org/10.1016/0304-3975(76)90061-X}{doi:10.1016/0304-3975(76)90061-X}.

\bibitem{qqWrath}
C.~Wrathall.
\newblock Complete sets and the polynomial-time hierarchy.
\newblock \emph{Theoretical Computer Science} \textbf{3} (1976), 23--33.
\newblock \href{https://doi.org/10.1016/0304-3975(76)90062-1}{doi:10.1016/0304-3975(76)90062-1}.

\bibitem{qqQBF}
L.~J.~Stockmeyer and A.~R.~Meyer.
\newblock Word problems requiring exponential time (preliminary report).
\newblock In \emph{STOC 1973}, 1--9, 1973.
\newblock \href{https://doi.org/10.1145/800125.804029}{doi:10.1145/800125.804029}.

\bibitem{qqGallery}
M.~Abrahamsen, A.~Adamaszek and T.~Miltzow.
\newblock The art gallery problem is $\exists\R$-complete.
\newblock \href{https://arxiv.org/abs/1704.06969}{arXiv:1704.06969}.

\bibitem{qqStade}
J.~Stade.
\newblock Probabilistically checkable proofs for the existential theory of the reals.
\newblock \href{https://arxiv.org/abs/2605.23517}{arXiv:2605.23517} (2026).

\bibitem{gg:BCR}
J.~Bochnak, M.~Coste and M.-F.~Roy.
\emph{Real Algebraic Geometry}.
Ergebnisse der Mathematik und ihrer Grenzgebiete, 3.~Folge,
vol.~36, Springer, 1998.
\href{https://doi.org/10.1007/978-3-662-03718-8}{doi:10.1007/978-3-662-03718-8}.

\bibitem{gg:BN}
K.~Bringmann and A.~Nusser.
Translating Hausdorff is hard: fine-grained lower bounds for
Hausdorff distance under translation.
\emph{Journal of Computational Geometry} \textbf{13}(2) (2022), 30--50.
\href{https://doi.org/10.20382/jocg.v13i2a3}{doi:10.20382/jocg.v13i2a3}.

\bibitem{gg:HKS}
D.~P.~Huttenlocher, K.~Kedem and M.~Sharir.
The upper envelope of Voronoi surfaces and its applications.
\emph{Discrete \& Computational Geometry} \textbf{9} (1993), 267--291.
\href{https://doi.org/10.1007/BF02189323}{doi:10.1007/BF02189323}.

\bibitem{gg:Koiran}
P.~Koiran.
The real dimension problem is $\mathrm{NP}_{\R}$-complete.
\emph{Journal of Complexity} \textbf{15} (1999), 227--238.
\href{https://doi.org/10.1006/jcom.1999.0502}{doi:10.1006/jcom.1999.0502}.

\bibitem{gg:complex}
P.~Koiran.
The complexity of local dimensions for constructible sets.
\emph{Journal of Complexity} \textbf{16} (2000), 311--323.
\href{https://doi.org/10.1006/jcom.1999.0536}{doi:10.1006/jcom.1999.0536}.

\bibitem{gg:Sauer}
N.~Sauer.
On the density of families of sets.
\emph{Journal of Combinatorial Theory, Series A} \textbf{13} (1972), 145--147.
\href{https://doi.org/10.1016/0097-3165(72)90019-2}{doi:10.1016/0097-3165(72)90019-2}.

\bibitem{corrLP}
M.~Laurent and S.~Poljak.
On a positive semidefinite relaxation of the cut polytope.
\emph{Linear Algebra and its Applications} \textbf{223--224}
(1995), 439--461.
\href{https://doi.org/10.1016/0024-3795(95)00271-R}{doi:10.1016/0024-3795(95)00271-R}.

\bibitem{corrLV}
M.~Laurent and A.~Varvitsiotis.
A new graph parameter related to bounded rank positive semidefinite matrix completions.
\href{https://arxiv.org/abs/1204.0734}{arXiv:1204.0734} (2012).
\end{thebibliography}
\end{document}